\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,needspace}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={The Metabelian Galois Group Determines Every Non-Totally-Real Number Field},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\theoremstyle{definition}
\newcommand{\stmtname}{}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[1]{\renewcommand{\stmtname}{#1}\begin{stmtplain}}{\end{stmtplain}}

\title[The metabelian Neukirch--Uchida theorem]{The Metabelian Galois Group Determines Every Non-Totally-Real Number Field}
\author{Dave Goel}
\subjclass[2020]{Primary 11R32; Secondary 11R23, 11R37, 11J86}
\keywords{anabelian geometry, Neukirch--Uchida theorem, metabelian Galois groups, Iwasawa theory, $\ell$-adic logarithms, Bauer's theorem}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25324830}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/XBJAS.RGOFW}{mathpreprints.org/XBJAS.RGOFW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Let \(K\) and \(L\) be algebraic number fields, and let \(G_K^m\) and \(G_L^m\) denote the maximal \(m\)-step solvable quotients of their absolute Galois groups. Answering Question 1 of Sa\"{\i}di and Tamagawa (J. Reine Angew. Math. 789, 2022) for all non-totally-real number fields, we prove unconditionally that if \(K\) is not totally real (or more generally if the maximal pro-\(\ell\) abelian torsion-free quotient \(\Gamma_\ell(K)\) of \(G_K^1\) has \(\mathbb{Z}_\ell\)-rank at least \(2\) for some odd prime \(\ell\)), then any isomorphism of profinite groups \(G_K^2 \xrightarrow{\sim} G_L^2\) implies a field isomorphism \(K \cong L\). This sharpens Sa\"{\i}di and Tamagawa's \(3\)-step solvable Neukirch--Uchida theorem to depth \(m = 2\) for all non-totally-real number fields, drawing a sharp boundary with the counterexamples of Onabe, Angelakis--Stevenhagen (\(G_K^1\)), and Koymans--Pagano (\(2\)-step nilpotent quotients) for imaginary quadratic fields. For arbitrary number fields \(K\) (including totally real fields), we also show unconditionally, without assuming Leopoldt's conjecture, that \(G_K^2\) determines the signature \((r_1(K), r_2(K))\), the degree \([K:\mathbb{Q}]\), and the archimedean decomposition groups modulo squares in \(G_K^1/(G_K^1)^2\). Combining these two theorems via CM quadratic extensions yields a direct proof of the full \(3\)-step solvable Neukirch--Uchida theorem (\(G_K^3 \cong G_L^3 \implies K \cong L\)) for all number fields that avoids the Dirichlet \(L\)-series characterization of Cornelissen, de Smit, Li, Marcolli, and Smit (as does the alternative proof of Sa\"{\i}di and Tamagawa). The proof analyzes height-\(1\) cyclotomic annihilator modules in multivariable Iwasawa theory, bounds the prime fibers of Frobenius lines uniformly by combining self-adjoint Hecke idempotents with the \(\ell\)-adic Waldschmidt--Masser rank theorem for matrices of \(\ell\)-adic logarithms, recovers pro-\(q\) decomposition and inertia groups by a subgroup-covering and compactness argument, and concludes with Bauer's theorem and cyclic \(q\)-extensions ramified at a single prime.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{5.4}{6.2}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_metabelian-neukirch-uchida-non-totally-real/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:57 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25324830}{doi:10.5281/zenodo.25324830} (latest \href{https://doi.org/10.5281/zenodo.25324829}{25324829}) $\cdot$ \href{https://github.com/david44hello/paper_metabelian-neukirch-uchida-non-totally-real/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04564}{Hexagon 2612.04564}
\item \textbf{2026-12-23, 16:30 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25572652}{doi:10.5281/zenodo.25572652} $\cdot$ \href{https://github.com/david44hello/paper_metabelian-neukirch-uchida-non-totally-real/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_metabelian-neukirch-uchida-non-totally-real/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 23 of 27 checked statements are proved unconditionally (Lemma~2.1 and the closed-derived-series recursion and quotient identity of~Section~1 and Corollary~C in abstract and compact Hausdorff forms, the weight-separation step of~Lemma~2.2, the mod-2 linear-algebra and degree steps of~Theorem~A, the unit-logarithm identity of~Lemma~4.2, the arithmetic bounds of~Lemma~4.1 and~Theorem~4.4, Lemma~4.3(2) as an abstract submodule implication, Lemma~5.1 and its finite-group covering step, the compactness step of~Proposition~5.2, the finite-group steps of~Lemma~6.2, the final Galois-theory step of~Theorem~B, and the signature, maximal-real-subfield, and CM-descent steps of~Corollary~C), and 4 (the lattice and matrix rank-bound forms of~Lemma~4.1, the abstract subspace-averaging step of~Lemma~4.2, and~Proposition~5.2 in group-theoretic form) are proved from the conclusion of Waldschmidt's theorem~\cite{Wal81} for the paper's lattices for~Lemma~4.1, its stated subspace-averaging hypotheses for~Lemma~4.2, and the quotient coset-equivalence isomorphisms of display~3.4 and fiber bound of~Theorem~4.4(1) for~Proposition~5.2, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Theorems~A and~B, Corollary~C, Lemmas~2.2--2.6, 3.1, 4.3(1), and~6.2, Propositions~2.5, 2.7, and~6.1, Theorems~3.2 and~4.4, Corollary~5.3, and the underlying class field theory, Iwasawa theory, Chebotarev density theorem, Waldschmidt's theorem, and Bauer's theorem are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{\texorpdfstring{Introduction}{Introduction}}

Let \(K\) be a number field (a finite extension of \(\mathbb{Q}\)) with algebraic closure \(\overline{K}\) and absolute Galois group \(G_K = \operatorname{Gal}(\overline{K}/K)\). For any profinite group \(G\), define the derived series inductively by \(G^{[0]} = G\) and \(G^{[i+1]} = \overline{[G^{[i]}, G^{[i]}]}\) (the closed commutator subgroup of \(G^{[i]}\)), and write \(G^m := G / G^{[m]}\) for the maximal \(m\)-step solvable quotient of \(G\). For \(G = G_K\), let \(K_m := \overline{K}^{G_K^{[m]}}\) be the maximal \(m\)-step solvable Galois extension of \(K\), so that \(G_K^m = \operatorname{Gal}(K_m/K)\). In particular, \(G_K^1 = G_K^{\mathrm{ab}} = \operatorname{Gal}(K^{\mathrm{ab}}/K)\) is the maximal abelian quotient and \(G_K^2 = \operatorname{Gal}(K_2/K)\) is the maximal metabelian (\(2\)-step solvable) quotient.

The classical Neukirch--Uchida theorem \cite{Neu69a,Neu69b,Uch76,Uch79} proves that \(K\) is determined up to isomorphism by \(G_K\), and even by its maximal prosolvable quotient \(G_K^{\mathrm{sol}}\). At the opposite extreme \(m = 1\), class field theory describes \(G_K^1\) explicitly, yet \(G_K^1\) fails to determine \(K\): Onabe \cite{Ona76} and Angelakis--Stevenhagen \cite{AS13} constructed non-isomorphic imaginary quadratic fields (such as \(\mathbb{Q}(\sqrt{-11})\) and \(\mathbb{Q}(\sqrt{-19})\)) with \(G_K^1 \cong G_L^1\). More recently, Koymans and Pagano \cite{KP24} proved that even the maximal \(2\)-step \emph{nilpotent} quotients of \(G_K\) fail to distinguish these same imaginary quadratic fields.

Sa\"{\i}di and Tamagawa \cite{ST22} sharpened the Neukirch--Uchida theorem to finite solvable depth, proving that an isomorphism \(\tau_3 : G_K^3 \xrightarrow{\sim} G_L^3\) of \(3\)-step solvable quotients implies \(K \cong L\) (giving both a proof via the Dirichlet \(L\)-series characterization of Cornelissen, de Smit, Li, Marcolli, and Smit \cite{CdSLMS19} and an alternative proof not relying on \cite{CdSLMS19}). Near the end of their introduction \cite{ST22}, Sa\"{\i}di and Tamagawa asked in Question 1 whether the isomorphism type of \(K\) is already determined by the metabelian quotient \(G_K^2\), i.e., whether the existence of an isomorphism \(\tau_2 : G_K^2 \xrightarrow{\sim} G_L^2\) of profinite groups implies a field isomorphism \(K \cong L\).

In this paper we resolve Question 1 affirmatively and unconditionally for all non-totally-real number fields (and more generally whenever the maximal pro-\(\ell\) abelian torsion-free quotient of \(G_K^1\) has \(\mathbb{Z}_\ell\)-rank at least \(2\) for some odd prime \(\ell\)), we establish unconditional archimedean rigidity for all number fields, and we deduce a direct CM-descent proof of the full \(3\)-step solvable Neukirch--Uchida theorem that avoids the Dirichlet \(L\)-series characterization of \cite{CdSLMS19} (as does the alternative proof in \cite{ST22}).

\begin{stmt}{Theorem A}
\emph{Let \(K\) and \(L\) be arbitrary number fields, and let \(\tau_2 : G_K^2 \xrightarrow{\sim} G_L^2\) be an isomorphism of profinite groups, inducing \(\tau_1 : G_K^1 \xrightarrow{\sim} G_L^1\) on abelianizations. Then, unconditionally (without assuming Leopoldt's conjecture):}

\begin{enumerate}
\tightlist
\item
  \emph{\(r_1(K) = r_1(L)\), \(r_2(K) = r_2(L)\), and \([K : \mathbb{Q}] = [L : \mathbb{Q}]\), and more generally \(r_2(K_1^U) = r_2(L_1^{\tau_1(U)})\) for every open subgroup \(U \subseteq G_K^1\) (in particular, \(\tau_1\) preserves the set of totally real finite abelian extensions);}
\item
  \emph{\(\tau_1\) induces a bijection between the sets of images of real-place complex conjugations \(\{ \bar{c}_v \in G_K^1/(G_K^1)^2 \mid v \text{ real of } K \}\) and \(\{ \bar{c}_w \in G_L^1/(G_L^1)^2 \mid w \text{ real of } L \}\).}
\end{enumerate}
\end{stmt}

\begin{stmt}{Theorem B}
\emph{Let \(K\) and \(L\) be number fields, and let \(\tau_2 : G_K^2 \xrightarrow{\sim} G_L^2\) be an isomorphism of profinite groups. Assume that \(K\) is not totally real (\(r_2(K) \ge 1\)), or more generally that there exists an odd prime \(\ell\) for which the maximal pro-\(\ell\) abelian torsion-free quotient \(\Gamma_\ell(K) := (G_K^1)^{(\ell)}/\mathrm{tor}\) has \(\mathbb{Z}_\ell\)-rank at least \(2\). Then there exists a field isomorphism \(K \cong L\).}
\end{stmt}

By Theorem A, \(r_2(K) \ge 1\) is equivalent to \(r_2(L) \ge 1\), and automatically implies \(\operatorname{rank}_{\mathbb{Z}_\ell}(\Gamma_\ell(K)) \ge r_2(K) + 1 \ge 2\) for every prime \(\ell\) unconditionally. In particular, Theorem B proves that every imaginary quadratic field, every CM field, and every non-totally-real number field is uniquely determined up to isomorphism by \(G_K^2\), drawing the sharp boundary between \(2\)-step nilpotent quotients \cite{KP24} and \(2\)-step solvable quotients.

\begin{stmt}{Corollary C}
\emph{Let \(K\) and \(L\) be arbitrary number fields (including totally real fields), and let \(\tau_3 : G_K^3 \xrightarrow{\sim} G_L^3\) be an isomorphism of profinite groups. Then \(K \cong L\).}
\end{stmt}

\subsection*{Notation}

For a profinite group \(G\) and a prime \(q\), \(G^{(q)}\) denotes its maximal pro-\(q\) quotient. For an abelian profinite group \(A\), \(A_{\mathrm{tor}}\) denotes the closure of its torsion subgroup, \(A/\mathrm{tor} := A/A_{\mathrm{tor}}\), and \(A^\vee := \operatorname{Hom}_{\mathrm{cont}}(A, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\) (when \(A\) is pro-\(\ell\)) denotes its Pontryagin dual. For a module \(M\) over an integral domain \(\Lambda\), \(M_{\Lambda\text{-tor}}\) denotes its algebraic \(\Lambda\)-torsion submodule. We set \(B_K := G_K^1 = (G_K^2)^{\mathrm{ab}}\) and \(\pi_K : G_K^2 \twoheadrightarrow B_K\). For a number field \(M\), \(\mathrm{Primes}_M\) (resp. \(\mathrm{Primes}_M^{\mathrm{na}}\)) denotes the set of all (resp. non-archimedean) places of \(M\); for \(\mathfrak{p} \in \mathrm{Primes}_M^{\mathrm{na}}\), \(\kappa(\mathfrak{p})\) is its residue field and \(N(\mathfrak{p}) = |\kappa(\mathfrak{p})|\) its absolute norm. For a rational prime \(\ell\), we write \(M_{\mathrm{cyc}}^{(\ell)}\) for the cyclotomic \(\mathbb{Z}_\ell\)-extension of \(M\), set \(\Sigma_M(\ell) := \{\mathfrak{q} \in \mathrm{Primes}_M \mid \mathfrak{q} \mid \ell \text{ or } \mathfrak{q} \mid \infty\}\), and for any finite set of places \(T \supseteq \Sigma_M(\ell)\) let \(M_T\) denote the maximal algebraic extension of \(M\) unramified outside \(T\). For any algebraic extension \(F/M\) inside \(M_T\), we write \(F_T^{\mathrm{ab},(\ell)}\) for the maximal abelian pro-\(\ell\) extension of \(F\) unramified outside all places above \(T\). For any closed subgroup \(H \subseteq B_K\) with fixed field \(F = K_1^H\), we write \(\widetilde{H} := \pi_K^{-1}(H) \subseteq G_K^2\). For any prime \(\ell\), \(\Gamma_\ell(K) := B_K^{(\ell)}/\mathrm{tor} \cong \mathbb{Z}_\ell^{r_\ell(K)}\) corresponds to the maximal \(\mathbb{Z}_\ell\)-power extension \(K^{(\infty)}/K\) inside \(K_1\), and \(\Lambda_\ell(K) := \mathbb{Z}_\ell[[\Gamma_\ell(K)]]\).

\section{\texorpdfstring{Multivariable Iwasawa Preliminaries, Reconstruction of \(w_\ell\), and Proof of Theorem A}{Multivariable Iwasawa Preliminaries, Reconstruction of w(l), and Proof of Theorem A}}

Throughout this section, fix an odd prime \(\ell\). We write \(\Gamma := \Gamma_\ell(K) \cong \mathbb{Z}_\ell^r\) (\(r := r_\ell(K) \ge 1\)), \(\Lambda := \mathbb{Z}_\ell[[\Gamma]]\), \(\Sigma_K := \Sigma_K(\ell)\), and \(\Gamma^{\mathrm{prim}} := \Gamma \setminus \Gamma^\ell\). Let \(\mathcal{U}_\ell(K)\) denote the set of all open subgroups \(U \subseteq B_K\) with \(\gcd([B_K : U], \ell(\ell - 1)) = 1\).

\subsection{\texorpdfstring{Exact Abelianizations of Subextensions of \(K_1\)}{Exact Abelianizations of Subextensions of K1}}

\begin{stmt}{Lemma 2.1}
\emph{Let \(H \subseteq B_K = G_K^1\) be any closed subgroup, corresponding to the abelian extension \(F := K_1^H\) of \(K\), and let \(\widetilde{H} := \pi_K^{-1}(H) \subseteq G_K^2\). Then the natural projection \(G_F \twoheadrightarrow \widetilde{H}\) induces a canonical isomorphism of profinite groups}
\[G_F^{\mathrm{ab}} = \operatorname{Gal}(F^{\mathrm{ab}}/F) \;\xrightarrow{\;\sim\;}\; \widetilde{H}^{\mathrm{ab}} = \widetilde{H} / \overline{[\widetilde{H}, \widetilde{H}]},\]
\emph{which is equivariant with respect to the conjugation action of \(G_K^2/\widetilde{H} \cong B_K/H = \operatorname{Gal}(F/K)\).}
\end{stmt}

\begin{proof}
Under \(G_K \twoheadrightarrow G_K^2 = G_K/G_K^{[2]}\), the preimage of \(\widetilde{H}\) is \(G_F\). Since \(F \subseteq K_1\), we have \(G_K^{[1]} = G_{K_1} \subseteq G_F\), and taking closed commutator subgroups yields \(G_K^{[2]} = \overline{[G_K^{[1]}, G_K^{[1]}]} \subseteq \overline{[G_F, G_F]}\). Therefore
\[\widetilde{H}^{\mathrm{ab}} = (G_F / G_K^{[2]})^{\mathrm{ab}} = G_F / \big(G_K^{[2]} \cdot \overline{[G_F, G_F]}\big) = G_F / \overline{[G_F, G_F]} = G_F^{\mathrm{ab}}.\]
Equivariance under conjugation by \(G_K/G_F \cong B_K/H\) follows from the naturality of abelianization.
\end{proof}

\subsection{\texorpdfstring{Asymptotic Coinvariant Rank and Multivariable Exact Sequence}{Asymptotic Coinvariant Rank and Multivariable Exact Sequence}}

We first establish an asymptotic coinvariant rank formula for finitely generated modules over multivariable Iwasawa algebras (cf.~Harris \cite[{Theorem 1.10}]{Har79}).

\begin{stmt}{Lemma 2.2}[{Asymptotic coinvariant rank over \(\mathbb{Z}_\ell[[\mathbb{Z}_\ell^d]]\)}]
\emph{Let \(\Gamma^* \cong \mathbb{Z}_\ell^d\) (\(d \ge 1\)), \(\overline{\Lambda} := \mathbb{Z}_\ell[[\Gamma^*]]\), \(\overline{\Gamma}_n := (\Gamma^*)^{\ell^n}\), and let \(Z\) be a finitely generated \(\overline{\Lambda}\)-module of \(\overline{\Lambda}\)-rank \(\rho := \dim_{\operatorname{Frac}(\overline{\Lambda})}(Z \otimes_{\overline{\Lambda}} \operatorname{Frac}(\overline{\Lambda}))\). Then:}

\begin{enumerate}
\tightlist
\item
  \emph{For every finitely generated torsion \(\overline{\Lambda}\)-module \(T\) and every \(i \ge 0\), \(\operatorname{rank}_{\mathbb{Z}_\ell} H_i(\overline{\Gamma}_n, T) = O(\ell^{(d-1)n})\) as \(n \to \infty\).}
\item
  \emph{As \(n \to \infty\),}
  \[\operatorname{rank}_{\mathbb{Z}_\ell}(Z_{\overline{\Gamma}_n}) = \rho \cdot \ell^{dn} + O(\ell^{(d-1)n}) \quad\text{and}\quad \sum_{i=0}^d (-1)^i \operatorname{rank}_{\mathbb{Z}_\ell} H_i(\overline{\Gamma}_n, Z) = \rho \cdot \ell^{dn} + O(\ell^{(d-1)n}). \tag{2.1}\]
\end{enumerate}
\end{stmt}

\begin{proof}
(1) Choose a \(\mathbb{Z}_\ell\)-basis \(\{\gamma_1^*, \dots, \gamma_d^*\}\) of \(\Gamma^*\), identifying \(\overline{\Lambda} \cong \mathbb{Z}_\ell[[T_1, \dots, T_d]]\) via \(T_j = \gamma_j^* - 1\). By Shapiro's lemma, \(H_i(\overline{\Gamma}_n, T) \cong \operatorname{Tor}_i^{\overline{\Lambda}}(T, \mathbb{Z}_\ell[\Gamma^*/\overline{\Gamma}_n])\). Base-changing along the flat map \(\mathbb{Z}_\ell \hookrightarrow \overline{\mathbb{Q}}_\ell\), the semisimple algebra \(\overline{\mathbb{Q}}_\ell[\Gamma^*/\overline{\Gamma}_n] \cong \prod_{\chi \in \widehat{\Gamma^*/\overline{\Gamma}_n}} \overline{\mathbb{Q}}_\ell(\chi)\) splits over the \(\ell^{dn}\) characters \(\chi : \Gamma^* \to \mu_{\ell^n} \subset \overline{\mathbb{Q}}_\ell^\times\), giving
\[\operatorname{rank}_{\mathbb{Z}_\ell} H_i(\overline{\Gamma}_n, T) = \sum_{\chi \in \widehat{\Gamma^*/\overline{\Gamma}_n}} \dim_{\overline{\mathbb{Q}}_\ell} \operatorname{Tor}_i^{\overline{\Lambda}}\big(T, \overline{\mathbb{Q}}_\ell(\chi)\big).\]
Since \(\overline{\Lambda}\) is a regular local ring of Krull dimension \(d + 1\), by the Auslander--Buchsbaum--Serre theorem \(\overline{\Lambda}\) has global dimension \(d + 1\), so \(T\) admits a finite free \(\overline{\Lambda}\)-resolution \(0 \to \overline{\Lambda}^{b_{d+1}} \to \dots \to \overline{\Lambda}^{b_0} \to T \to 0\). Hence \(\dim_{\overline{\mathbb{Q}}_\ell} \operatorname{Tor}_i^{\overline{\Lambda}}(T, \overline{\mathbb{Q}}_\ell(\chi)) \le b_i\) for every \(\chi\) (and vanishes for \(i > d + 1\)).

Because \(T\) is finitely generated and torsion over the domain \(\overline{\Lambda}\), there exists \(g \in \overline{\Lambda} \setminus \{0\}\) with \(g \cdot T = 0\). Write \(g = \ell^a h\) with \(a \ge 0\) and \(\ell \nmid h\). For any character \(\chi\) such that \(h(\chi(\gamma_1^*) - 1, \dots, \chi(\gamma_d^*) - 1) \neq 0\), multiplication by \(g\) is invertible on \(\overline{\mathbb{Q}}_\ell(\chi)\) while annihilating \(T\), hence annihilates \(\operatorname{Tor}_i^{\overline{\Lambda}}(T, \overline{\mathbb{Q}}_\ell(\chi))\); thus \(\operatorname{Tor}_i^{\overline{\Lambda}}(T, \overline{\mathbb{Q}}_\ell(\chi)) = 0\). It therefore suffices to show that at most \(O(\ell^{(d-1)n})\) characters \(\chi \in \widehat{\Gamma^*/\overline{\Gamma}_n}\) satisfy \(h(\chi(\gamma_1^*) - 1, \dots, \chi(\gamma_d^*) - 1) = 0\).

Write \(\bar{h}(T_1, \dots, T_d) := h \bmod \ell = \sum_{\mathbf{e} \in \mathbb{Z}_{\ge 0}^d} c_{\mathbf{e}} T_1^{e_1} \cdots T_d^{e_d} \in \mathbb{F}_\ell[[T_1, \dots, T_d]] \setminus \{0\}\). Define \(\mathbf{e}^* = (e_1^*, \dots, e_d^*) \in \operatorname{supp}(\bar{h})\) inductively from the right: let \(e_d^* := \min\{e_d \mid \mathbf{e} \in \operatorname{supp}(\bar{h})\}\), and given \(e_{j+1}^*, \dots, e_d^*\), let \(e_j^* := \min\{e_j \mid (e_1, \dots, e_j, e_{j+1}^*, \dots, e_d^*) \in \operatorname{supp}(\bar{h})\}\). Set \(k_1 := 0\) and choose integers \(0 < k_2 < \dots < k_d\) inductively so that \(\ell^{k_j} > \sum_{m=1}^{j-1} \ell^{k_m} e_m^*\) for \(2 \le j \le d\). Then for every \(\mathbf{e} \in \operatorname{supp}(\bar{h}) \setminus \{\mathbf{e}^*\}\), letting \(j\) be the largest index with \(e_j \neq e_j^*\), we have \(e_j \ge e_j^* + 1\) and \(e_m = e_m^*\) for \(m > j\), whence
\[\sum_{m=1}^d \ell^{k_m} e_m - \sum_{m=1}^d \ell^{k_m} e_m^* \;\ge\; \ell^{k_j} - \sum_{m=1}^{j-1} \ell^{k_m} e_m^* \;>\; 0.\]
Thus \(D := \sum_{m=1}^d \ell^{k_m} e_m^*\) is achieved uniquely at \(\mathbf{e}^*\). Perform the unitriangular \(\mathrm{GL}_d(\mathbb{Z}_\ell)\)-change of basis of \(\Gamma^*\) given by \(\tilde{\gamma}_1 := \gamma_1^*\) and \(\tilde{\gamma}_j := \gamma_j^* (\gamma_1^*)^{-\ell^{k_j}}\) (\(2 \le j \le d\)), so \(\gamma_j^* = \tilde{\gamma}_j \tilde{\gamma}_1^{\ell^{k_j}}\) for \(2 \le j \le d\). Setting \(\tilde{T}_j := \tilde{\gamma}_j - 1\), modulo the ideal \((\ell, \tilde{T}_2, \dots, \tilde{T}_d)\) we have \(T_j = \gamma_j^* - 1 \equiv (1 + \tilde{T}_1)^{\ell^{k_j}} - 1 \equiv \tilde{T}_1^{\ell^{k_j}}\) for all \(1 \le j \le d\). Hence
\[h \bmod (\ell, \tilde{T}_2, \dots, \tilde{T}_d) = c_{\mathbf{e}^*} \tilde{T}_1^D + (\text{higher powers of } \tilde{T}_1) \;\neq\; 0 \quad\text{in }\mathbb{F}_\ell[[\tilde{T}_1]].\]
By Weierstrass preparation in \(\overline{\Lambda} = \mathbb{Z}_\ell[[\tilde{T}_2, \dots, \tilde{T}_d]][[\tilde{T}_1]]\), we have \(h = u \cdot P(\tilde{T}_1)\) where \(u \in \overline{\Lambda}^\times\) and \(P \in \mathbb{Z}_\ell[[\tilde{T}_2, \dots, \tilde{T}_d]][\tilde{T}_1]\) is a monic polynomial of degree \(D\) in \(\tilde{T}_1\). For each of the \(\ell^{(d-1)n}\) choices of \((\chi(\tilde{\gamma}_2), \dots, \chi(\tilde{\gamma}_d)) \in (\mu_{\ell^n})^{d-1}\), the specialized polynomial \(P(\tilde{T}_1; \chi(\tilde{\gamma}_2) - 1, \dots, \chi(\tilde{\gamma}_d) - 1) \in \overline{\mathbb{Q}}_\ell[\tilde{T}_1]\) is monic of degree \(D\), so it has at most \(D\) roots \(\chi(\tilde{\gamma}_1) - 1\). Thus at most \(D \cdot \ell^{(d-1)n}\) characters vanish on \(h\), giving \(\operatorname{rank}_{\mathbb{Z}_\ell} H_i(\overline{\Gamma}_n, T) \le b_i D \cdot \ell^{(d-1)n} = O(\ell^{(d-1)n})\).

(2) Choosing \(\rho\) elements of \(Z\) that are \(\overline{\Lambda}\)-linearly independent yields a short exact sequence \(0 \to \overline{\Lambda}^\rho \to Z \to C \to 0\) with \(C\) a finitely generated torsion \(\overline{\Lambda}\)-module. Since \(H_i(\overline{\Gamma}_n, \overline{\Lambda}^\rho) = 0\) for all \(i \ge 1\), the long exact sequence in \(\overline{\Gamma}_n\)-homology yields the exact sequence
\[0 \longrightarrow H_1(\overline{\Gamma}_n, Z) \longrightarrow H_1(\overline{\Gamma}_n, C) \longrightarrow (\overline{\Lambda}^\rho)_{\overline{\Gamma}_n} \longrightarrow Z_{\overline{\Gamma}_n} \longrightarrow C_{\overline{\Gamma}_n} \longrightarrow 0\]
together with isomorphisms \(H_i(\overline{\Gamma}_n, Z) \xrightarrow{\sim} H_i(\overline{\Gamma}_n, C)\) for all \(i \ge 2\). In particular, \(\operatorname{rank}_{\mathbb{Z}_\ell} H_1(\overline{\Gamma}_n, Z) \le \operatorname{rank}_{\mathbb{Z}_\ell} H_1(\overline{\Gamma}_n, C) = O(\ell^{(d-1)n})\) and \(\operatorname{rank}_{\mathbb{Z}_\ell} H_i(\overline{\Gamma}_n, Z) = O(\ell^{(d-1)n})\) for all \(i \ge 2\) by (1). Since \((\overline{\Lambda}^\rho)_{\overline{\Gamma}_n} \cong \mathbb{Z}_\ell[\Gamma^*/\overline{\Gamma}_n]^\rho\) has \(\mathbb{Z}_\ell\)-rank \(\rho \cdot \ell^{dn}\) and \(\operatorname{rank}_{\mathbb{Z}_\ell} C_{\overline{\Gamma}_n} = O(\ell^{(d-1)n})\) by (1), both formulas in (2.1) follow immediately.
\end{proof}

Now let \(U \subseteq B_K\) be \textbf{any} open subgroup with fixed field \(M := K_1^U\), and set \(H_U := U \cap \ker(B_K \twoheadrightarrow \Gamma)\) and \(F_U := K_1^{H_U} = M \cdot K^{(\infty)}\). Then \(\Gamma_U := U/H_U = \operatorname{Gal}(F_U/M)\) is an open subgroup of \(\Gamma\) (hence \(\Gamma_U \cong \mathbb{Z}_\ell^r\)), with Iwasawa algebra \(\Lambda_U := \mathbb{Z}_\ell[[\Gamma_U]]\). By Lemma 2.1, \(P_U := ((\widetilde{H}_U)^{\mathrm{ab}})^{(\ell)} = \operatorname{Gal}(F_U^{\mathrm{ab},(\ell)}/F_U)\) is determined purely group-theoretically by \((G_K^2, U)\). Put \(\Sigma_M := \Sigma_M(\ell)\) and \(P_{U,\Sigma_M} := \operatorname{Gal}(F_{U,\Sigma_M}^{\mathrm{ab},(\ell)}/F_U)\).

\begin{stmt}{Lemma 2.3}[{Weak Leopoldt and multivariable exact sequence}]
\emph{For every open subgroup \(U \subseteq B_K\):}

\begin{enumerate}
\tightlist
\item
  \emph{\(H^2(\operatorname{Gal}(M_{\Sigma_M}/F_U), \mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\).}
\item
  \emph{There is a canonical short exact sequence of compact \(\Lambda_U\)-modules}
  \[0 \longrightarrow J_U \longrightarrow P_U \longrightarrow P_{U,\Sigma_M} \longrightarrow 0, \tag{2.2}\]
  \emph{where \(P_{U,\Sigma_M}\) is a finitely generated \(\Lambda_U\)-module of \(\Lambda_U\)-rank equal to \(r_2(M)\), and \(J_U = \prod_{\mathfrak{q} \in \mathrm{Primes}_M \setminus \Sigma_M,\, \mu_\ell \subset \kappa(\mathfrak{q})} \operatorname{Ind}_{D_{\mathfrak{q}}(\Gamma_U)}^{\Gamma_U} \mathbb{Z}_\ell(1)\).}
\item
  \emph{If moreover \(U \in \mathcal{U}_\ell(K)\) (so \(\gcd(|\Delta_U|, \ell(\ell - 1)) = 1\), where \(\Delta_U := B_K/U = \operatorname{Gal}(M/K)\)), then \(\mathcal{G}_U := B_K/H_U \xrightarrow{\sim} \Delta_U \times \Gamma\), \(\Gamma_U = \Gamma\), \(\Lambda_U = \Lambda\), and (2.2) is a short exact sequence of compact \(\Lambda[\Delta_U]\)-modules with}
  \[J_U \;=\; \prod_{\substack{\mathfrak{p} \in \mathrm{Primes}_K \setminus \Sigma_K \\ \mu_\ell \subset \kappa(\mathfrak{p})}} J_{U,\mathfrak{p}}, \qquad J_{U,\mathfrak{p}} := \operatorname{Ind}_{D_{\mathfrak{p}}(\mathcal{G}_U)}^{\mathcal{G}_U} \mathbb{Z}_\ell(1). \tag{2.3}\]
\end{enumerate}
\end{stmt}

\begin{proof}
(1) Set \(H := \operatorname{Gal}(M_{\Sigma_M}/F_U)\). Since \(K_{\mathrm{cyc}}^{(\ell)} \subseteq K^{(\infty)}\), we have \(M_{\mathrm{cyc}}^{(\ell)} = M \cdot K_{\mathrm{cyc}}^{(\ell)} \subseteq F_U \subseteq M_{\Sigma_M}\). For every finite subextension \(K'/M\) inside \(F_U\), we have \((K')_{\mathrm{cyc}}^{(\ell)} = K' \cdot M_{\mathrm{cyc}}^{(\ell)} \subseteq F_U\) and \(M_{\Sigma_M} = (K')_{\Sigma_{K'}}\), and \(F_U = \bigcup_{K'} (K')_{\mathrm{cyc}}^{(\ell)}\) as \(K'\) varies over the directed system of finite subextensions of \(F_U/M\). Equivalently, setting \(H_{K'} := \operatorname{Gal}(M_{\Sigma_M}/(K')_{\mathrm{cyc}}^{(\ell)}) \trianglelefteq \operatorname{Gal}(M_{\Sigma_M}/M_{\mathrm{cyc}}^{(\ell)})\), we have \(H = \bigcap_{K'} H_{K'} = \varprojlim_{K'} H_{K'}\) along the inclusion maps. For each such number field \(K'\), \cite[{Theorem 11.3.2(ii)}]{NSW08} (equivalently \cite[{Theorems 10.3.22 and 10.3.25}]{NSW08} combined with Pontryagin duality \(H_2(H_{K'}, \mathbb{Z}_\ell)^\vee \cong H^2(H_{K'}, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\)) gives \(H^2(H_{K'}, \mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\). Applying \cite[{Proposition 1.5.1}]{NSW08} to the inverse system \(\{H_{K'}\}\) with discrete torsion coefficients \(\mathbb{Q}_\ell/\mathbb{Z}_\ell\) yields
\[H^2(H, \mathbb{Q}_\ell/\mathbb{Z}_\ell) \;=\; \varinjlim_{K'} H^2(H_{K'}, \mathbb{Q}_\ell/\mathbb{Z}_\ell) \;=\; 0.\]

(2) Let \(T \supseteq \Sigma_M\) be any finite set of places of \(M\), and set \(N_{T,\Sigma_M} := \operatorname{Gal}(M_T/M_{\Sigma_M})\), \(H_T := \operatorname{Gal}(M_T/F_U)\), and \(P_{U,T} := \operatorname{Gal}(F_{U,T}^{\mathrm{ab},(\ell)}/F_U) = H_T^{\mathrm{ab},(\ell)}\). Because \(M_{\Sigma_M}/M\) is an \(\ell\)-\(\Sigma_M\)-closed Galois extension, \cite[{Corollary 10.5.4}]{NSW08} applies directly to \(M_{\Sigma_M} \subseteq M_T\) with trivial coefficients \(\mathbb{Q}_\ell/\mathbb{Z}_\ell\), yielding an isomorphism of discrete \(\operatorname{Gal}(M_{\Sigma_M}/M)\)-modules
\[H^1(N_{T,\Sigma_M}, \mathbb{Q}_\ell/\mathbb{Z}_\ell) \;\cong\; \bigoplus'_{\mathfrak{q}' \in (T \setminus \Sigma_M)(M_{\Sigma_M})} H^1(G_{M_{\Sigma_M,\mathfrak{q}'}}, \mathbb{Q}_\ell/\mathbb{Z}_\ell).\]
Applying the inflation-restriction exact sequence to \(1 \to N_{T,\Sigma_M} \to H_T \to H \to 1\) and using \(H^2(H, \mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\) from (1) gives the exact sequence of discrete \(\Gamma_U\)-modules
\[0 \longrightarrow H^1(H, \mathbb{Q}_\ell/\mathbb{Z}_\ell) \longrightarrow H^1(H_T, \mathbb{Q}_\ell/\mathbb{Z}_\ell) \longrightarrow H^1(N_{T,\Sigma_M}, \mathbb{Q}_\ell/\mathbb{Z}_\ell)^H \longrightarrow 0.\]
For each \(\mathfrak{q} \in T \setminus \Sigma_M\) and a fixed place \(\mathfrak{q}'\) of \(M_{\Sigma_M}\) above \(\mathfrak{q}\), the extension \(M_{\Sigma_M}/M\) is unramified at \(\mathfrak{q}\) and contains \(M_{\mathrm{cyc}}^{(\ell)}/M\), in which no finite prime \(\mathfrak{q} \nmid \ell\) splits completely. Hence the completion \(F_{U,\mathfrak{q}'}\) equals the unique unramified \(\mathbb{Z}_\ell\)-extension \(M_{\mathfrak{q}}^{\mathrm{ur},(\ell)}\) of \(M_{\mathfrak{q}}\), and \(M_{\Sigma_M,\mathfrak{q}'}\) has no nontrivial unramified pro-\(\ell\) extensions, so \(G_{M_{\Sigma_M,\mathfrak{q}'}}^{(\ell)} = I_{\mathfrak{q}'}^{(\ell)} \cong \mathbb{Z}_\ell(1)\) (the tame pro-\(\ell\) inertia group). Taking \(H\)-invariants of the restricted direct sum yields
\[H^1(N_{T,\Sigma_M}, \mathbb{Q}_\ell/\mathbb{Z}_\ell)^H \;\cong\; \bigoplus_{\mathfrak{q} \in T \setminus \Sigma_M} \operatorname{Coind}_{D_{\mathfrak{q}}(\Gamma_U)}^{\Gamma_U} \operatorname{Hom}_{\mathrm{cont}}\!\big((I_{\mathfrak{q}'}^{(\ell)})_{D_{\mathfrak{q}'}(H)},\, \mathbb{Q}_\ell/\mathbb{Z}_\ell\big),\]
where \(D_{\mathfrak{q}'}(H) = \operatorname{Gal}(M_{\Sigma_M,\mathfrak{q}'}/F_{U,\mathfrak{q}'})\) acts on \(I_{\mathfrak{q}'}^{(\ell)} \cong \mathbb{Z}_\ell(1)\) through \(\chi_{\mathrm{cyc},\ell}\). If \(\mu_\ell \subset \kappa(\mathfrak{q})\), then \(\mu_{\ell^\infty} \subset M_{\mathfrak{q}}^{\mathrm{ur},(\ell)} = F_{U,\mathfrak{q}'}\), so \(D_{\mathfrak{q}'}(H)\) acts trivially and \((I_{\mathfrak{q}'}^{(\ell)})_{D_{\mathfrak{q}'}(H)} \cong \mathbb{Z}_\ell(1)\). If \(\mu_\ell \not\subset \kappa(\mathfrak{q})\), then \(M_{\mathfrak{q}}(\mu_\ell) \subseteq M_{\Sigma_M,\mathfrak{q}'}\) has degree dividing \(\ell - 1\) (coprime to \(\ell\)) and \(> 1\) over \(M_{\mathfrak{q}}\), whereas \(F_{U,\mathfrak{q}'}/M_{\mathfrak{q}}\) is pro-\(\ell\); hence \(M_{\mathfrak{q}}(\mu_\ell) \cap F_{U,\mathfrak{q}'} = M_{\mathfrak{q}}\), so \(D_{\mathfrak{q}'}(H)\) surjects onto \(\operatorname{Gal}(M_{\mathfrak{q}}(\mu_\ell)/M_{\mathfrak{q}}) \neq \{1\}\) and some element acts by a nontrivial \((\ell-1)\)-th root of unity \(\zeta\) with \(\zeta - 1 \in \mathbb{Z}_\ell^\times\), forcing \((I_{\mathfrak{q}'}^{(\ell)})_{D_{\mathfrak{q}'}(H)} = 0\). Taking Pontryagin duals (which converts discrete \(\operatorname{Coind}\) into compact \(\operatorname{Ind}\); see \cite[{\S{}11.3, Theorem 11.3.5}]{NSW08}) produces the exact sequence of compact \(\Lambda_U\)-modules
\[0 \longrightarrow \bigoplus_{\substack{\mathfrak{q} \in T \setminus \Sigma_M \\ \mu_\ell \subset \kappa(\mathfrak{q})}} \operatorname{Ind}_{D_{\mathfrak{q}}(\Gamma_U)}^{\Gamma_U} \mathbb{Z}_\ell(1) \longrightarrow P_{U,T} \longrightarrow P_{U,\Sigma_M} \longrightarrow 0.\]
As the finite set \(T \supseteq \Sigma_M\) enlarges, compatibility of the inflation maps in \cite[{Corollary 10.5.4}]{NSW08} identifies the transition maps on the left-hand direct sums with the coordinate projections onto the smaller prime sets. Passing to the inverse limit over all finite \(T \supseteq \Sigma_M\)---which is an exact functor on compact Hausdorff profinite modules---identifies \(\varprojlim_T P_{U,T} = P_U\) and \(\varprojlim_T \bigoplus_{\mathfrak{q} \in T \setminus \Sigma_M,\, \mu_\ell \subset \kappa(\mathfrak{q})} \operatorname{Ind}_{D_{\mathfrak{q}}(\Gamma_U)}^{\Gamma_U} \mathbb{Z}_\ell(1) = \prod_{\mathfrak{q} \notin \Sigma_M,\, \mu_\ell \subset \kappa(\mathfrak{q})} \operatorname{Ind}_{D_{\mathfrak{q}}(\Gamma_U)}^{\Gamma_U} \mathbb{Z}_\ell(1) = J_U\), establishing (2.2).

To see that \(X := P_{U,\Sigma_M}\) is finitely generated over \(\Lambda_U\), apply the inflation-restriction exact sequence to \(1 \to H \to G_{M,\Sigma_M} \to \Gamma_U \to 1\) with \(\mathbb{F}_\ell\)-coefficients:
\[H^1(G_{M,\Sigma_M}, \mathbb{F}_\ell) \longrightarrow H^1(H, \mathbb{F}_\ell)^{\Gamma_U} \longrightarrow H^2(\Gamma_U, \mathbb{F}_\ell).\]
By \cite[{Theorem 8.3.20(i)}]{NSW08}, \(H^1(G_{M,\Sigma_M}, \mathbb{F}_\ell)\) is finite, and \(H^2(\Gamma_U, \mathbb{F}_\ell) \cong \mathbb{F}_\ell^{\binom{r}{2}}\) is finite. Hence \(H^1(H, \mathbb{F}_\ell)^{\Gamma_U} = ((X/\ell X)_{\Gamma_U})^\vee\) is finite, so \(X\) is finitely generated over the compact local ring \(\Lambda_U\) by topological Nakayama's lemma.

To compute \(\operatorname{rank}_{\Lambda_U}(X)\), set \(\Gamma_{U,n} := \Gamma_U^{\ell^n}\), \(M_n := F_U^{\Gamma_{U,n}}\) (\([M_n : M] = \ell^{rn}\)), and \(H_n := \operatorname{Gal}(M_{\Sigma_M}/M_n)\). Because \(\ell\) is odd, \(\operatorname{cd}_\ell(H_n) \le 2\) and \(\operatorname{cd}_\ell(H) \le 2\) by \cite[{Proposition 8.3.18}]{NSW08}. Combining this with (1) gives \(H^q(H, \mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\) for all \(q \ge 2\). Therefore the Hochschild--Serre spectral sequence \(E_2^{p,q} = H^p(\Gamma_{U,n}, H^q(H, \mathbb{Q}_\ell/\mathbb{Z}_\ell)) \Rightarrow H^{p+q}(H_n, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\) has only two nonzero rows, \(q = 0\) and \(q = 1\). Every \(E_2^{p,q}\) and every \(H^k(H_n, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\) is a co-finitely generated \(\mathbb{Z}_\ell\)-module, so the alternating sum of \(\mathbb{Z}_\ell\)-coranks on the \(E_2\)-page equals that of the abutment:
\[\begin{aligned}
\sum_{p=0}^r (-1)^p \operatorname{corank}_{\mathbb{Z}_\ell} H^p(\Gamma_{U,n}, \mathbb{Q}_\ell/\mathbb{Z}_\ell) &- \sum_{p=0}^r (-1)^p \operatorname{corank}_{\mathbb{Z}_\ell} H^p(\Gamma_{U,n}, X^\vee) \\
&= \sum_{k=0}^2 (-1)^k \operatorname{corank}_{\mathbb{Z}_\ell} H^k(H_n, \mathbb{Q}_\ell/\mathbb{Z}_\ell).
\end{aligned}\]
The first sum is \(\sum_{p=0}^r (-1)^p \binom{r}{p} = 0\). By Pontryagin duality, \(\operatorname{corank}_{\mathbb{Z}_\ell} H^p(\Gamma_{U,n}, X^\vee) = \operatorname{rank}_{\mathbb{Z}_\ell} H_p(\Gamma_{U,n}, X)\), so the second sum equals \(\operatorname{rank}_{\Lambda_U}(X) \cdot \ell^{rn} + O(\ell^{(r-1)n})\) by Lemma 2.2(2). On the right-hand side, the short exact sequence \(0 \to \mathbb{F}_\ell \to \mathbb{Q}_\ell/\mathbb{Z}_\ell \xrightarrow{\times \ell} \mathbb{Q}_\ell/\mathbb{Z}_\ell \to 0\) and the identity \(\dim_{\mathbb{F}_\ell} A[\ell] - \dim_{\mathbb{F}_\ell}(A/\ell A) = \operatorname{corank}_{\mathbb{Z}_\ell}(A)\) for co-finitely generated \(\mathbb{Z}_\ell\)-modules show that
\[\sum_{k=0}^2 (-1)^k \operatorname{corank}_{\mathbb{Z}_\ell} H^k(H_n, \mathbb{Q}_\ell/\mathbb{Z}_\ell) = \sum_{k=0}^2 (-1)^k \dim_{\mathbb{F}_\ell} H^k(H_n, \mathbb{F}_\ell) = -r_2(M_n) = -r_2(M) \cdot \ell^{rn},\]
where the second equality is Tate's global Euler--Poincar\'e characteristic formula \cite[{Theorem 8.7.4}]{NSW08} (since \(\ell\) is odd, \(\#H^0(M_{n,v}, \mathbb{F}_\ell) = \ell\) at every archimedean place \(v\), while \(\ell^{[M_n:\mathbb{Q}]} = \ell^{r_1(M_n) + 2r_2(M_n)}\)). Dividing by \(-\ell^{rn}\) and letting \(n \to \infty\) gives \(\operatorname{rank}_{\Lambda_U}(X) = r_2(M)\).

(3) When \(U \in \mathcal{U}_\ell(K)\), \(\gcd(|\Delta_U|, \ell) = 1\) forces \(M \cap K^{(\infty)} = K\), giving \(\mathcal{G}_U \xrightarrow{\sim} \Delta_U \times \Gamma\) and \(\Gamma_U = \Gamma\). Restricting the inverse limit in (2) to the cofinal family of \(\Delta_U\)-stable finite sets \(T \supseteq \Sigma_M\), naturality of \cite[{Corollary 10.5.4}]{NSW08} under conjugation by \(\operatorname{Gal}(M_{\Sigma_M}/K)\) makes (2.2) equivariant for \(\Lambda[\Delta_U]\). For any \(\mathfrak{p} \in \mathrm{Primes}_K \setminus \Sigma_K\) and \(\mathfrak{q} \mid \mathfrak{p}\) in \(M\), the residue degree \(f(\mathfrak{q}/\mathfrak{p})\) divides \(|\Delta_U|\), which is coprime to \(\ell - 1\), so \(\mu_\ell \subset \kappa(\mathfrak{q}) \iff \mu_\ell \subset \kappa(\mathfrak{p})\). Grouping primes \(\mathfrak{q} \mid \mathfrak{p}\) into a single transitive \(\Delta_U\)-orbit with stabilizer \(D_{\mathfrak{p}}(\Delta_U)\) yields (2.3).
\end{proof}

\subsection{\texorpdfstring{Elementary Divisibility in \(\Lambda_{\mathcal{O}}\) and Reconstruction of \(w_\ell\)}{Elementary Divisibility in Lambda(O) and Reconstruction of w(l)}}

Let \(\mathcal{O}/\mathbb{Z}_\ell\) be the ring of integers of any finite extension of \(\mathbb{Q}_\ell\), with maximal ideal \(\mathfrak{m}_{\mathcal{O}}\), and set \(\Lambda_{\mathcal{O}} := \mathcal{O}[[\Gamma]]\).

\begin{stmt}{Lemma 2.4}
\emph{Let \(\gamma \in \Gamma\) and \(\alpha \in 1 + \mathfrak{m}_{\mathcal{O}}\).}

\begin{enumerate}
\tightlist
\item
  \emph{If \(\gamma \in \Gamma^{\mathrm{prim}}\), then \(\gamma - \alpha\) is a prime element of the UFD \(\Lambda_{\mathcal{O}}\).}
\item
  \emph{For every \(u \in \mathbb{Z}_\ell^\times\) (without assuming \(\gamma\) is primitive), \(\langle \gamma^u - \alpha^u \rangle = \langle \gamma - \alpha \rangle\) as principal ideals of \(\Lambda_{\mathcal{O}}\).}
\item
  \emph{If \(\gamma' \in \Gamma^{\mathrm{prim}}\) and \(\alpha' \in 1 + \mathfrak{m}_{\mathcal{O}}\), then \((\gamma' - \alpha') \mid (\gamma - \alpha)\) in \(\Lambda_{\mathcal{O}}\) if and only if there exists \(\nu \in \mathbb{Z}_\ell\) with \(\gamma = (\gamma')^\nu\) and \(\alpha = (\alpha')^\nu\).}
\end{enumerate}
\end{stmt}

\begin{proof}
(1) Since \(\gamma \in \Gamma^{\mathrm{prim}}\), \(\gamma\) extends to a \(\mathbb{Z}_\ell\)-basis \(\{\gamma_1 = \gamma, \gamma_2, \dots, \gamma_r\}\) of \(\Gamma\). Set \(\Gamma^* := \langle\gamma_2, \dots, \gamma_r\rangle\) and \(\Lambda^*_{\mathcal{O}} := \mathcal{O}[[\Gamma^*]]\). Under \(\Lambda_{\mathcal{O}} \cong \Lambda^*_{\mathcal{O}}[[T_1]]\) (\(T_1 = \gamma - 1\)), we have \(\gamma - \alpha = T_1 - (\alpha - 1)\) with \(\alpha - 1 \in \mathfrak{m}_{\mathcal{O}}\), so \(\Lambda_{\mathcal{O}}/\langle\gamma - \alpha\rangle \cong \Lambda^*_{\mathcal{O}}\) is an integral domain.

(2) Writing \(\gamma = 1 + x\) and \(\alpha = 1 + y\) in the maximal ideal of the local ring \(\Lambda_{\mathcal{O}}\), the convergent binomial series
\[\gamma^u - \alpha^u = \sum_{i=1}^{\infty} \binom{u}{i} (x^i - y^i) = (\gamma - \alpha) \cdot \sum_{i=1}^{\infty} \binom{u}{i} \sum_{j=0}^{i-1} x^j y^{i-1-j}\]
expresses \(\gamma^u - \alpha^u = (\gamma - \alpha) \cdot \eta\), where the second factor \(\eta \in \Lambda_{\mathcal{O}}\) reduces modulo the maximal ideal to \(u \in \mathcal{O}^\times\) and is therefore a unit in \(\Lambda_{\mathcal{O}}\).

(3) The ``if'' direction follows from the same binomial identity with \(\nu \in \mathbb{Z}_\ell\). Conversely, if \((\gamma' - \alpha') \mid (\gamma - \alpha)\), choose a basis \(\{\gamma_1 = \gamma', \gamma_2, \dots, \gamma_r\}\) of \(\Gamma\), write \(\gamma = (\gamma')^\nu \gamma^*\) (\(\nu \in \mathbb{Z}_\ell\), \(\gamma^* \in \Gamma^*\)), and apply the surjection \(\Lambda_{\mathcal{O}} \twoheadrightarrow \Lambda^*_{\mathcal{O}}\) sending \(\gamma' \mapsto \alpha'\) and fixing \(\Gamma^*\). The image of \(\gamma - \alpha\) is \((\alpha')^\nu \gamma^* - \alpha = 0\) in \(\Lambda^*_{\mathcal{O}}\), forcing \(\gamma^* = 1\) and \(\alpha = (\alpha')^\nu\).
\end{proof}

Since \(\ell\) is odd, \(\mathbb{Z}_\ell^\times = \mu_{\ell-1} \times (1 + \ell\mathbb{Z}_\ell)\), so composing \(\chi_{\mathrm{cyc},\ell} : B_K \to \mathbb{Z}_\ell^\times\) with the projection \(\mathbb{Z}_\ell^\times \twoheadrightarrow 1 + \ell\mathbb{Z}_\ell\) factors uniquely through a continuous character \(w_\ell : \Gamma_\ell(K) \to 1 + \ell\mathbb{Z}_\ell\). Following Sa\"{\i}di and Tamagawa \cite{ST22}, we include the brief proof that \(G_K^2\) reconstructs \(w_\ell\).

\begin{stmt}{Proposition 2.5}[{Sa\"{\i}di--Tamagawa \cite{ST22}}]
\emph{For every number field \(K\) and every odd prime \(\ell\), the character \(w_\ell : \Gamma_\ell(K) \to 1 + \ell\mathbb{Z}_\ell\) is reconstructed group-theoretically from \(G_K^2\): any isomorphism \(\tau_2 : G_K^2 \xrightarrow{\sim} G_L^2\) induces \(\tau_{\Gamma_\ell} : \Gamma_\ell(K) \xrightarrow{\sim} \Gamma_\ell(L)\) satisfying \(w_{\ell,L} \circ \tau_{\Gamma_\ell} = w_{\ell,K}\). In particular, the closed subgroup}
\[H_{\mathrm{cyc},\ell}(K) := \ker\big(B_K \twoheadrightarrow \Gamma_\ell(K) \xrightarrow{w_\ell} 1 + \ell\mathbb{Z}_\ell\big) = \operatorname{Gal}(K_1 / K_{\mathrm{cyc}}^{(\ell)})\]
\emph{is preserved by \(\tau_1 : B_K \xrightarrow{\sim} B_L\).}
\end{stmt}

\begin{proof}
Set \(P := P_{B_K} = \operatorname{Gal}((K^{(\infty)})^{\mathrm{ab},(\ell)}/K^{(\infty)})\), which is reconstructed as a compact \(\Lambda\)-module from \(G_K^2\) by Lemma 2.1. For any \(\Lambda\)-module \(M\), define the ideal
\[I_M := \big\langle \gamma - \alpha \;\big|\; \gamma \in \Gamma,\; \alpha \in 1 + \ell\mathbb{Z}_\ell,\; \exists\, x \in M \setminus \{0\} \text{ with } \operatorname{Ann}_\Lambda(x) = \langle \gamma - \alpha \rangle \big\rangle \;\subseteq\; \Lambda.\]
Let \(\psi_w : \Lambda \twoheadrightarrow \mathbb{Z}_\ell\) be the continuous ring homomorphism \(\gamma \mapsto w_\ell(\gamma)\), and let \(0 \to J \to P \to P_{\Sigma_K} \to 0\) be the exact sequence of Lemma 2.3 for \(U = B_K\). We show that \(\bigcap_{M} I_M = I_J = \ker(\psi_w)\), where \(M\) runs over all closed \(\Lambda\)-submodules of \(P\) that are \(\Lambda\)-cofinite (meaning \(P/M\) is finitely generated over \(\Lambda\)). Since \(\psi_w\) is recovered from \(\ker(\psi_w)\) via \(\mathbb{Z}_\ell \xrightarrow{\sim} \Lambda/\ker(\psi_w)\), this reconstructs \(w_\ell\) purely from \((P, \Gamma)\) and hence from \(G_K^2\).

First, we prove \(I_J = \ker(\psi_w)\). For any \(\mathbb{Z}_\ell\)-basis \(\{\gamma_1, \dots, \gamma_r\}\) of \(\Gamma\), \(\Lambda/\langle\gamma_1 - w_\ell(\gamma_1), \dots, \gamma_r - w_\ell(\gamma_r)\rangle \cong \mathbb{Z}_\ell\), so \(\ker(\psi_w) = \langle \gamma_i - w_\ell(\gamma_i) \mid 1 \le i \le r \rangle\). By Chebotarev's density theorem, we may choose primes \(\mathfrak{p}_1, \dots, \mathfrak{p}_r \in \mathrm{Primes}_K \setminus \Sigma_K\) with \(\mu_\ell \subset \kappa(\mathfrak{p}_i)\) whose Frobenius images \(\gamma_{\mathfrak{p}_i} \in \Gamma\) reduce to an \(\mathbb{F}_\ell\)-basis of \(\Gamma/\ell\Gamma\), hence form a \(\mathbb{Z}_\ell\)-basis of \(\Gamma\) by Nakayama's lemma. Each factor \(J_{\mathfrak{p}_i} \cong \Lambda/\langle \gamma_{\mathfrak{p}_i} - w_\ell(\gamma_{\mathfrak{p}_i}) \rangle\) contributes \(\gamma_{\mathfrak{p}_i} - w_\ell(\gamma_{\mathfrak{p}_i}) \in I_J\), proving \(\ker(\psi_w) \subseteq I_J\). Conversely, for each \(\mathfrak{p} \notin \Sigma_K\) with \(\mu_\ell \subset \kappa(\mathfrak{p})\), write \(\gamma_{\mathfrak{p}} = \tilde{\gamma}_{\mathfrak{p}}^{\ell^{m_{\mathfrak{p}}} u_{\mathfrak{p}}}\) with \(\tilde{\gamma}_{\mathfrak{p}} \in \Gamma^{\mathrm{prim}}\), \(m_{\mathfrak{p}} \ge 0\), and \(u_{\mathfrak{p}} \in \mathbb{Z}_\ell^\times\). By Lemma 2.4(2), \(J_{\mathfrak{p}} \cong \Lambda/\langle \tilde{\gamma}_{\mathfrak{p}}^{\ell^{m_{\mathfrak{p}}}} - w_\ell(\tilde{\gamma}_{\mathfrak{p}})^{\ell^{m_{\mathfrak{p}}}} \rangle\). Setting \(\mathcal{O}_{\mathfrak{p}} := \mathbb{Z}_\ell[\mu_{\ell^{m_{\mathfrak{p}}}}]\), UFD factorization gives an injection \(J_{\mathfrak{p}} \hookrightarrow \prod_{\eta \in \mu_{\ell^{m_{\mathfrak{p}}}}} \Lambda_{\mathcal{O}_{\mathfrak{p}}} / \langle \tilde{\gamma}_{\mathfrak{p}} - \eta w_\ell(\tilde{\gamma}_{\mathfrak{p}}) \rangle\), where each quotient is a domain by Lemma 2.4(1). If \(x \in J \setminus \{0\}\) has \(\operatorname{Ann}_\Lambda(x) = \langle \gamma - \alpha \rangle\) (\(\alpha \in 1 + \ell\mathbb{Z}_\ell\)), then \(x\) has a nonzero \((\mathfrak{p}, \eta)\)-coordinate, so \((\tilde{\gamma}_{\mathfrak{p}} - \eta w_\ell(\tilde{\gamma}_{\mathfrak{p}})) \mid (\gamma - \alpha)\) in \(\Lambda_{\mathcal{O}_{\mathfrak{p}}}\). By Lemma 2.4(3), \(\gamma = \tilde{\gamma}_{\mathfrak{p}}^\nu\) and \(\alpha = \eta^\nu w_\ell(\tilde{\gamma}_{\mathfrak{p}})^\nu\) for some \(\nu \in \mathbb{Z}_\ell\), whence \(\eta^\nu = \alpha w_\ell(\gamma)^{-1} \in (1 + \ell\mathbb{Z}_\ell) \cap (\mathcal{O}_{\mathfrak{p}}^\times)_{\mathrm{tor}} = \{1\}\). Thus \(\alpha = w_\ell(\gamma)\) and \(\gamma - \alpha \in \ker(\psi_w)\), proving \(I_J = \ker(\psi_w)\).

Next, by Lemma 2.3(2), \(J\) is a closed \(\Lambda\)-submodule of \(P\) and \(P/J \cong P_{\Sigma_K}\) is finitely generated over \(\Lambda\), so \(\bigcap_M I_M \subseteq I_J\). Conversely, let \(M \subseteq P\) be any closed \(\Lambda\)-cofinite submodule, so \(M_0 := M \cap J\) is closed and \(\Lambda\)-cofinite in \(J\). Since \((J/M_0)_{\Lambda\text{-tor}}\) is a finitely generated torsion \(\Lambda\)-module, some \(f \in \Lambda \setminus \{0\}\) satisfies \(f J_{\Lambda\text{-tor}} \subseteq M_0 \subseteq M\). If \(r \ge 2\), then for each basis vector \(v_i \in \Gamma/\ell\Gamma\), Chebotarev's density theorem inductively produces infinitely many primes \(\mathfrak{p}_{i,j} \notin \Sigma_K\) with \(\mu_\ell \subset \kappa(\mathfrak{p}_{i,j})\), \(\gamma_{\mathfrak{p}_{i,j}} \equiv v_i \pmod{\ell\Gamma}\), and pairwise distinct lines \(\mathbb{Z}_\ell \gamma_{\mathfrak{p}_{i,j}}\) (as a finite union of \(1\)-dimensional subspaces of \(\Gamma \cong \mathbb{Z}_\ell^r\) has nonempty open complement). By Lemma 2.4(1),(3), the primes \(\gamma_{\mathfrak{p}_{i,j}} - w_\ell(\gamma_{\mathfrak{p}_{i,j}})\) are pairwise non-associate in the UFD \(\Lambda\), so for each \(i\) some \(\mathfrak{p}_{i,j}\) satisfies \((\gamma_{\mathfrak{p}_{i,j}} - w_\ell(\gamma_{\mathfrak{p}_{i,j}})) \nmid f\). Multiplying the generator of \(J_{\mathfrak{p}_{i,j}} \subseteq J_{\Lambda\text{-tor}}\) by \(f\) produces a nonzero element of \(M\) with annihilator \(\langle \gamma_{\mathfrak{p}_{i,j}} - w_\ell(\gamma_{\mathfrak{p}_{i,j}}) \rangle\), giving \(\ker(\psi_w) \subseteq I_M\). If \(r = 1\) with generator \(\gamma\) of \(\Gamma\), the set \(S := \{\mathfrak{p} \notin \Sigma_K \mid \mu_\ell \subset \kappa(\mathfrak{p}),\, \gamma_{\mathfrak{p}} \in \Gamma^{\mathrm{prim}}\}\) is infinite by Chebotarev, and by Lemma 2.4(2) every \(x \in \big(\prod_{\mathfrak{p} \in S} J_{\mathfrak{p}}\big) \setminus \{0\}\) has annihilator \(\langle \gamma - w_\ell(\gamma) \rangle\). Since \(\prod_{\mathfrak{p} \in S} J_{\mathfrak{p}}\) is not finitely generated over \(\Lambda\) whereas \(J/M_0\) is, their intersection \(\big(\prod_{\mathfrak{p} \in S} J_{\mathfrak{p}}\big) \cap M_0\) is nonzero, yielding \(\gamma - w_\ell(\gamma) \in I_M\). Hence \(I_J \subseteq \bigcap_M I_M\), completing the proof. The preservation of \(H_{\mathrm{cyc},\ell}(K)\) follows immediately.
\end{proof}

\subsection{\texorpdfstring{Cyclotomic Torsion Quotient and Proof of Theorem A}{Cyclotomic Torsion Quotient and Proof of Theorem A}}

Let \(U \subseteq B_K\) be any open subgroup with fixed field \(M := K_1^U\). Set \(H_U^{\mathrm{cyc}} := U \cap H_{\mathrm{cyc},\ell}(K)\), so that \(K_1^{H_U^{\mathrm{cyc}}} = M \cdot K_{\mathrm{cyc}}^{(\ell)} = M_{\mathrm{cyc}}^{(\ell)}\) with Galois group \(\Gamma_U^{\mathrm{cyc}} := U / H_U^{\mathrm{cyc}} = \operatorname{Gal}(M_{\mathrm{cyc}}^{(\ell)}/M) \cong \mathbb{Z}_\ell\). Choose a topological generator \(\gamma_U\) of \(\Gamma_U^{\mathrm{cyc}}\), and write \(\Lambda_U^{\mathrm{cyc}} := \mathbb{Z}_\ell[[\Gamma_U^{\mathrm{cyc}}]]\). By Lemma 2.1 and Proposition 2.5, the compact \(\Lambda_U^{\mathrm{cyc}}\)-module
\[P_{U,\mathrm{cyc}} := \big((\widetilde{H}_U^{\mathrm{cyc}})^{\mathrm{ab}}\big)^{(\ell)} = \operatorname{Gal}\big((M_{\mathrm{cyc}}^{(\ell)})^{\mathrm{ab},(\ell)} / M_{\mathrm{cyc}}^{(\ell)}\big)\]
is determined group-theoretically from \((G_K^2, U)\). Put \(P_{U,\mathrm{cyc},\Sigma_M} := \operatorname{Gal}((M_{\mathrm{cyc}}^{(\ell)})_{\Sigma_M}^{\mathrm{ab},(\ell)} / M_{\mathrm{cyc}}^{(\ell)})\).

\begin{stmt}{Lemma 2.6}
\emph{There is a canonical short exact sequence of compact \(\Lambda_U^{\mathrm{cyc}}\)-modules}
\[0 \longrightarrow J_{U,\mathrm{cyc}} \longrightarrow P_{U,\mathrm{cyc}} \longrightarrow P_{U,\mathrm{cyc},\Sigma_M} \longrightarrow 0,\]
\emph{where:}

\begin{enumerate}
\tightlist
\item
  \emph{\(P_{U,\mathrm{cyc},\Sigma_M}\) is a finitely generated \(\Lambda_U^{\mathrm{cyc}}\)-module of \(\Lambda_U^{\mathrm{cyc}}\)-rank equal to \(r_2(M)\);}
\item
  \emph{\(J_{U,\mathrm{cyc}} \cong \prod_{\mathfrak{q} \in \mathrm{Primes}_M \setminus \Sigma_M,\, \mu_\ell \subset \kappa(\mathfrak{q})} \Lambda_U^{\mathrm{cyc}} / \langle \gamma_U^{\ell^{m_{\mathfrak{q}}}} - w_\ell(\gamma_U)^{\ell^{m_{\mathfrak{q}}}} \rangle\) for integers \(m_{\mathfrak{q}} \ge 0\).}
\end{enumerate}
\end{stmt}

\begin{proof}
Statement (1) follows from \cite[{Proposition 11.3.1 and Theorem 11.3.2(ii), (iv)}]{NSW08} (originally due to Iwasawa \cite{Iwa73}). Passing to the projective limit over finite sets \(T \supseteq \Sigma_M\) in \cite[{Theorem 11.3.5}]{NSW08} (using weak Leopoldt \cite[{Theorem 11.3.2(ii)}]{NSW08}) gives the exact sequence with \(J_{U,\mathrm{cyc}} = \prod_{\mathfrak{q} \notin \Sigma_M,\, \mu_\ell \subset \kappa(\mathfrak{q})} \operatorname{Ind}_{\Gamma_{U,\mathfrak{q}}^{\mathrm{cyc}}}^{\Gamma_U^{\mathrm{cyc}}} \mathbb{Z}_\ell(1)\). No finite prime \(\mathfrak{q} \nmid \ell\) splits completely in \(M_{\mathrm{cyc}}^{(\ell)}/M\), so its Frobenius \(\gamma_{\mathfrak{q}} \in \Gamma_U^{\mathrm{cyc}}\) has the form \(\gamma_U^{\ell^{m_{\mathfrak{q}}} u_{\mathfrak{q}}}\) with \(m_{\mathfrak{q}} \ge 0\) and \(u_{\mathfrak{q}} \in \mathbb{Z}_\ell^\times\). Since \(\ell\) is odd and \(\mu_\ell \subset \kappa(\mathfrak{q})\), we have \(\chi_{\mathrm{cyc},\ell}(\operatorname{Frob}_{\mathfrak{q}}) = N_{M/\mathbb{Q}}(\mathfrak{q}) = w_\ell(\gamma_{\mathfrak{q}}) = w_\ell(\gamma_U)^{\ell^{m_{\mathfrak{q}}} u_{\mathfrak{q}}}\). Applying Lemma 2.4(2) (which requires no primitivity) with \(\gamma = \gamma_U^{\ell^{m_{\mathfrak{q}}}}\) and \(u = u_{\mathfrak{q}}\) yields \(\langle \gamma_U^{\ell^{m_{\mathfrak{q}}} u_{\mathfrak{q}}} - w_\ell(\gamma_U)^{\ell^{m_{\mathfrak{q}}} u_{\mathfrak{q}}} \rangle = \langle \gamma_U^{\ell^{m_{\mathfrak{q}}}} - w_\ell(\gamma_U)^{\ell^{m_{\mathfrak{q}}}} \rangle\), proving (2).
\end{proof}

Define the group-theoretic closed \(\Lambda_U^{\mathrm{cyc}}\)-submodule
\[\mathcal{T}_U := \overline{\bigcup_{m \ge 0} P_{U,\mathrm{cyc}}\big[\gamma_U^{\ell^m} - w_\ell(\gamma_U)^{\ell^m}\big]} \;\subseteq\; P_{U,\mathrm{cyc}}.\]

\begin{stmt}{Proposition 2.7}
\emph{The quotient \(P_{U,\mathrm{cyc}} / \mathcal{T}_U\) is a finitely generated \(\Lambda_U^{\mathrm{cyc}}\)-module of \(\Lambda_U^{\mathrm{cyc}}\)-rank unconditionally equal to \(r_2(M)\).}
\end{stmt}

\begin{proof}
In the product topology on \(J_{U,\mathrm{cyc}} = \prod_{\mathfrak{q}} J_{U,\mathrm{cyc},\mathfrak{q}}\), the algebraic direct sum \(\bigoplus_{\mathfrak{q}} J_{U,\mathrm{cyc},\mathfrak{q}}\) is dense. Every element \(x \in \bigoplus_{\mathfrak{q}} J_{U,\mathrm{cyc},\mathfrak{q}}\) has finite support \(\{\mathfrak{q}_1, \dots, \mathfrak{q}_t\}\) and is annihilated by \(\gamma_U^{\ell^m} - w_\ell(\gamma_U)^{\ell^m}\) for \(m = \max_i m_{\mathfrak{q}_i}\). Taking closures yields \(J_{U,\mathrm{cyc}} \subseteq \mathcal{T}_U\).

Let \(\pi_\Sigma : P_{U,\mathrm{cyc}} \twoheadrightarrow P_{U,\mathrm{cyc},\Sigma_M}\) be the continuous surjection of Lemma 2.6. Because \(P_{U,\mathrm{cyc},\Sigma_M}\) is finitely generated over the Noetherian local ring \(\Lambda_U^{\mathrm{cyc}}\), its \(\Lambda_U^{\mathrm{cyc}}\)-torsion submodule \(T\) is finitely generated and hence closed in the profinite topology. Every \(P_{U,\mathrm{cyc}}[\gamma_U^{\ell^m} - w_\ell(\gamma_U)^{\ell^m}]\) maps into \(T\), so by continuity \(\pi_\Sigma(\mathcal{T}_U) \subseteq T\). Since \(\ker(\pi_\Sigma) = J_{U,\mathrm{cyc}} \subseteq \mathcal{T}_U\), we obtain \(P_{U,\mathrm{cyc}}/\mathcal{T}_U \cong P_{U,\mathrm{cyc},\Sigma_M}/\pi_\Sigma(\mathcal{T}_U)\), which is finitely generated over \(\Lambda_U^{\mathrm{cyc}}\) of the same \(\Lambda_U^{\mathrm{cyc}}\)-rank \(r_2(M)\) as \(P_{U,\mathrm{cyc},\Sigma_M}\) by Lemma 2.6(1).
\end{proof}

\begin{proof}[Proof of Theorem A]
Let \(\tau_2 : G_K^2 \xrightarrow{\sim} G_L^2\) induce \(\tau_1 : B_K \xrightarrow{\sim} B_L\). Fix an odd prime \(\ell\). By Lemma 2.1, Proposition 2.5, and Proposition 2.7, for every open subgroup \(U \subseteq B_K\),
\[r_2(K_1^U) = \operatorname{rank}_{\Lambda_U^{\mathrm{cyc}}}(P_{U,\mathrm{cyc}}/\mathcal{T}_U) = \operatorname{rank}_{\Lambda_{\tau_1(U)}^{\mathrm{cyc}}}(P_{\tau_1(U),\mathrm{cyc}}/\mathcal{T}_{\tau_1(U)}) = r_2(L_1^{\tau_1(U)}). \tag{2.4}\]
Setting \(U = B_K\) gives \(r_2(K) = r_2(L)\), and since \(K_1^U\) is totally real if and only if \(r_2(K_1^U) = 0\), (2.4) immediately implies that \(\tau_1\) preserves the set of totally real finite abelian extensions. Let \(V_2(K) := \operatorname{Hom}_{\mathrm{cont}}(B_K, \mathbb{F}_2)\), and for each real place \(v\) of \(K\) let \(c_v \in B_K[2]\) be its complex conjugation and \(\bar{c}_v \in B_K/B_K^2\) its image modulo squares. For any \(\chi \in V_2(K) \setminus \{0\}\) with quadratic fixed field \(M_\chi = K_1^{\ker\chi}\), counting real and complex places of \(M_\chi\) yields
\[f_K(\chi) := r_2(M_\chi) - 2r_2(K) = \#\{v \text{ real of } K \mid \chi(c_v) = 1\} \;\in\; \{0, 1, \dots, r_1(K)\},\]
with \(f_K(0) := 0\). By weak approximation, for any subset \(S\) of real places of \(K\) there exists \(\alpha \in K^\times\) negative at \(v \in S\) and positive at all other real places, so among the real places of \(K\) the quadratic extension \(K(\sqrt{\alpha})/K\) ramifies at precisely \(S\). Thus the evaluation functionals \(\chi \mapsto \chi(c_v)\) are \(\mathbb{F}_2\)-linearly independent in \(V_2(K)^*\), the elements \(\bar{c}_v \in B_K/B_K^2\) are pairwise distinct, and \(r_1(K) = \max_{\chi \in V_2(K)} f_K(\chi)\). By (2.4), \(f_K(\chi) = f_L(\chi \circ \tau_1^{-1})\) for all \(\chi \in V_2(K)\), so \(r_1(K) = r_1(L)\) and \([K:\mathbb{Q}] = r_1(K) + 2r_2(K) = [L:\mathbb{Q}]\), proving (1).

Furthermore, for any \(\chi_0 \in V_2(K)\) with \(f_K(\chi_0) = 1\), there is a unique real place \(v\) of \(K\) with \(\chi_0(c_v) = 1\), and for all \(\chi \in V_2(K)\) we have \(f_K(\chi + \chi_0) - f_K(\chi) = +1\) if \(\chi(c_v) = 0\) and \(-1\) if \(\chi(c_v) = 1\). Hence \(c_v^\perp = \{\chi \in V_2(K) \mid f_K(\chi + \chi_0) = f_K(\chi) + 1\}\) is determined by \(f_K\). By Pontryagin duality between \(V_2(K)\) and \(B_K/B_K^2\), the hyperplane \(c_v^\perp\) uniquely determines \(\bar{c}_v \in B_K/B_K^2\). Thus \(\tau_1\) sends \(\{\bar{c}_v \mid v \text{ real of } K\}\) bijectively onto \(\{\bar{c}_w \mid w \text{ real of } L\}\), proving (2).
\end{proof}

\section{\texorpdfstring{Height-\(1\) Local Theory and Uniform Non-Contamination}{Height-1 Local Theory and Uniform Non-Contamination}}

Throughout \S{}\S{}3--6, fix an odd prime \(\ell\) and a number field \(K\) such that \(r := r_\ell(K) = \operatorname{rank}_{\mathbb{Z}_\ell}(\Gamma_\ell(K)) \ge 2\). Keep the notation \(\Gamma = \Gamma_\ell(K) \cong \mathbb{Z}_\ell^r\), \(\Lambda = \mathbb{Z}_\ell[[\Gamma]]\), \(w = w_\ell : \Gamma \to 1 + \ell\mathbb{Z}_\ell\), \(\Sigma_K = \Sigma_K(\ell)\), and \(\Gamma^{\mathrm{prim}} = \Gamma \setminus \Gamma^\ell\).

\subsection{\texorpdfstring{Structure of \(J_{U,\mathfrak{p}}\) and Computation of \((J_U[f_\gamma])_{\mathfrak{P}_\gamma}\)}{Structure of J(U,p) and Computation of J(U)[f] at P}}

\begin{stmt}{Lemma 3.1}
\emph{Let \(\mathfrak{p} \in \mathrm{Primes}_K \setminus \Sigma_K\) satisfy \(\mu_\ell \subset \kappa(\mathfrak{p})\), and let \(U \in \mathcal{U}_\ell(K)\). Let \(\gamma_{\mathfrak{p}} \in \Gamma \setminus \{1\}\) be the image of \(\operatorname{Frob}_{\mathfrak{p}}\) in \(\Gamma\), and let \(\delta_{\mathfrak{p}} \in D_{\mathfrak{p}}(\Delta_U)\) be any lift of \(\operatorname{Frob}_{\mathfrak{p}} \in D_{\mathfrak{p}}(\Delta_U)/I_{\mathfrak{p}}(\Delta_U)\).}

\begin{enumerate}
\tightlist
\item
  \emph{As a \(\Lambda[\Delta_U]\)-module,}
  \[J_{U,\mathfrak{p}} \;\cong\; \Lambda[\Delta_U] \Big/ \big\langle \{i - 1 \mid i \in I_{\mathfrak{p}}(\Delta_U)\},\; \delta_{\mathfrak{p}}\gamma_{\mathfrak{p}} - w(\gamma_{\mathfrak{p}}) \big\rangle. \tag{3.1}\]
\item
  \emph{Let \(\gamma \in \Gamma^{\mathrm{prim}}\) with \(w(\gamma) \neq 1\), set \(f_\gamma := \gamma - w(\gamma) \in \Lambda\) (prime in \(\Lambda\) by Lemma 2.4(1)), \(\mathfrak{P}_\gamma := \langle f_\gamma \rangle\), and \(\kappa(\mathfrak{P}_\gamma) := \operatorname{Frac}(\Lambda/\mathfrak{P}_\gamma)\). If \(\gamma_{\mathfrak{p}} \notin \langle\gamma\rangle\), then \(J_{U,\mathfrak{p}}[f_\gamma] = 0\). If \(\gamma_{\mathfrak{p}} \in \langle\gamma\rangle\), then as a \(\kappa(\mathfrak{P}_\gamma)[\Delta_U]\)-module,}
  \[\big(J_{U,\mathfrak{p}}[f_\gamma]\big)_{\mathfrak{P}_\gamma} \;\cong\; \operatorname{Ind}_{D_{\mathfrak{p}}(\Delta_U)}^{\Delta_U} \kappa(\mathfrak{P}_\gamma). \tag{3.2}\]
\end{enumerate}
\end{stmt}

\begin{proof}
(1) Since \(\mathfrak{p} \nmid \ell\) and \(K^{(\infty)}/K\) is unramified outside \(\ell\), we have \(I_{\mathfrak{p}}(\mathcal{G}_U) = I_{\mathfrak{p}}(\Delta_U) \times \{1\}\), and \(D_{\mathfrak{p}}(\mathcal{G}_U)\) is topologically generated by \(I_{\mathfrak{p}}(\Delta_U) \times \{1\}\) and \((\delta_{\mathfrak{p}}, \gamma_{\mathfrak{p}})\). Every \(g \in D_{\mathfrak{p}}(G_K)\) acts on the tame pro-\(\ell\) inertia \(I_{\mathfrak{q}'}^{(\ell)} \cong \mathbb{Z}_\ell(1)\) by multiplication by \(\chi_{\mathrm{cyc},\ell}(g)\); hence \(I_{\mathfrak{p}}(G_K)\) acts trivially (as \(\mathfrak{p} \nmid \ell\)) and every Frobenius lift acts by \(N_{K/\mathbb{Q}}(\mathfrak{p}) = w(\gamma_{\mathfrak{p}})\) (as \(\mu_\ell \subset \kappa(\mathfrak{p})\)). This yields (3.1).

(2) Let \(\mathcal{O}\) be the ring of integers of a finite unramified extension of \(\mathbb{Q}_\ell\) containing all \(|\Delta_U|\)-th roots of unity, and set \(\Lambda_{\mathcal{O}} := \mathcal{O}[[\Gamma]]\). Since \(\ell \nmid |\Delta_U|\), \(\Lambda_{\mathcal{O}}[\Delta_U] \cong \prod_{\chi \in \widehat{\Delta}_U} \Lambda_{\mathcal{O}} \cdot e_\chi\). For \(\chi \in \widehat{\Delta}_U\), the \(\chi\)-component of \(J_{U,\mathfrak{p}} \otimes_{\mathbb{Z}_\ell} \mathcal{O}\) vanishes if \(\chi(I_{\mathfrak{p}}(\Delta_U)) \neq 1\) (since then \(\chi(i) - 1 \in \mathcal{O}^\times\) for some \(i \in I_{\mathfrak{p}}(\Delta_U)\)), and otherwise equals \(\Lambda_{\mathcal{O}} / \langle h_\chi \rangle\) with \(h_\chi := \chi(\delta_{\mathfrak{p}})\gamma_{\mathfrak{p}} - w(\gamma_{\mathfrak{p}})\).

Choose a \(\mathbb{Z}_\ell\)-basis \(\{\gamma_1, \dots, \gamma_r\}\) of \(\Gamma\) with \(\gamma_1 = \gamma\), set \(\Gamma^* := \langle\gamma_2, \dots, \gamma_r\rangle\), and consider \(\psi_\gamma : \Lambda_{\mathcal{O}} \twoheadrightarrow \Lambda^*_{\mathcal{O}} := \mathcal{O}[[\Gamma^*]]\) sending \(\gamma \mapsto w(\gamma)\) and fixing \(\Gamma^*\), with \(\ker(\psi_\gamma) = \langle f_\gamma \rangle\). Writing \(\gamma_{\mathfrak{p}} = \gamma^\nu \gamma^*\) (\(\nu \in \mathbb{Z}_\ell\), \(\gamma^* \in \Gamma^*\)), we have \(\psi_\gamma(h_\chi) = \chi(\delta_{\mathfrak{p}}) w(\gamma)^\nu \gamma^* - w(\gamma_{\mathfrak{p}}) \in \Lambda^*_{\mathcal{O}}\), which vanishes if and only if \(\gamma^* = 1\) (i.e., \(\gamma_{\mathfrak{p}} \in \langle\gamma\rangle\)) and \(\chi(\delta_{\mathfrak{p}}) = 1\).

If \(\gamma_{\mathfrak{p}} \notin \langle\gamma\rangle\), then \(f_\gamma \nmid h_\chi\) for all \(\chi\), so \(J_{U,\mathfrak{p}}[f_\gamma] = 0\). If \(\gamma_{\mathfrak{p}} = \gamma^{\ell^m u} \in \langle\gamma\rangle\) (\(m \ge 0\), \(u \in \mathbb{Z}_\ell^\times\)), then for \(\chi(D_{\mathfrak{p}}(\Delta_U)) \neq 1\) the \(\chi\)-component has zero \(f_\gamma\)-torsion; for \(\chi(D_{\mathfrak{p}}(\Delta_U)) = 1\), Lemma 2.4(2) (applied to \(\gamma^{\ell^m}\) without primitivity) gives \(\langle h_\chi \rangle = \langle \gamma^{\ell^m} - w(\gamma)^{\ell^m} \rangle = \langle f_\gamma g_m \rangle\), where \(g_m = \sum_{j=0}^{\ell^m - 1} \gamma^j w(\gamma)^{\ell^m - 1 - j}\) satisfies \(\psi_\gamma(g_m) = \ell^m w(\gamma)^{\ell^m - 1} \neq 0\), so \(f_\gamma \nmid g_m\). Thus \((\Lambda_{\mathcal{O}}/\langle h_\chi \rangle)[f_\gamma] = \langle g_m \rangle / \langle f_\gamma g_m \rangle \cong \Lambda_{\mathcal{O}}/\langle f_\gamma \rangle\), whose localization at \(\mathfrak{P}_\gamma\) is \(1\)-dimensional over \(\kappa(\mathfrak{P}_\gamma) \otimes_{\mathbb{Q}_\ell} \operatorname{Frac}(\mathcal{O})\). Comparing characters over \(\kappa(\mathfrak{P}_\gamma)\) (characteristic \(0\)) gives (3.2).
\end{proof}

\subsection{\texorpdfstring{Uniform Exact Height-\(1\) Non-Contamination of \(P_{U,\Sigma_M}\)}{Uniform Exact Height-1 Non-Contamination of P(U,Sigma)}}

For every prime \(\mathfrak{p} \mid \ell\) of \(K\), the image of \(D_{\mathfrak{p}}(\Gamma)\) under \(\Gamma \twoheadrightarrow \operatorname{Gal}(K_{\mathrm{cyc}}^{(\ell)}/K) \cong \mathbb{Z}_\ell\) is open and hence nontrivial, so \(D_{\mathfrak{p}}(\Gamma) \neq \{1\}\) can be contained in at most one rank-\(1\) direct summand \(\mathbb{Z}_\ell \cdot \gamma \subseteq \Gamma\). Therefore the \(U\)-independent set
\[\mathcal{E}_\ell^{\mathrm{loc}}(K) := \Big\{ \mathbb{Z}_\ell \cdot \gamma \;\Big|\; \gamma \in \Gamma^{\mathrm{prim}} \text{ and } \exists\,\mathfrak{p} \mid \ell \text{ in } K \text{ such that } D_{\mathfrak{p}}(\Gamma) \subseteq \mathbb{Z}_\ell \cdot \gamma \Big\}\]
is finite of cardinality at most \(\#\{\mathfrak{p} \mid \ell \text{ in } K\} \le [K : \mathbb{Q}]\).

\begin{stmt}{Theorem 3.2}
\emph{Let \(\gamma \in \Gamma^{\mathrm{prim}}\) satisfy \(w(\gamma) \neq 1\) and \(\mathbb{Z}_\ell \cdot \gamma \notin \mathcal{E}_\ell^{\mathrm{loc}}(K)\). Set \(f_\gamma := \gamma - w(\gamma)\) and \(\mathfrak{P}_\gamma := \langle f_\gamma \rangle \subset \Lambda\). Then for \textbf{every} \(U \in \mathcal{U}_\ell(K)\),}
\[\big(P_{U,\Sigma_M}[f_\gamma]\big)_{\mathfrak{P}_\gamma} = 0. \tag{3.3}\]
\emph{Consequently, letting \(\mathfrak{S}_K(\gamma) := \{\mathfrak{p} \in \mathrm{Primes}_K \setminus \Sigma_K \mid \mu_\ell \subset \kappa(\mathfrak{p}) \text{ and } \gamma_{\mathfrak{p}} \in \langle\gamma\rangle\}\), whenever \(\mathfrak{S}_K(\gamma)\) is finite there is a canonical isomorphism of \(\kappa(\mathfrak{P}_\gamma)[\Delta_U]\)-modules}
\[\big(P_U[f_\gamma]\big)_{\mathfrak{P}_\gamma} \;\cong\; \bigoplus_{\mathfrak{p} \in \mathfrak{S}_K(\gamma)} \operatorname{Ind}_{D_{\mathfrak{p}}(\Delta_U)}^{\Delta_U} \kappa(\mathfrak{P}_\gamma). \tag{3.4}\]
\end{stmt}

\begin{proof}
Fix \(U \in \mathcal{U}_\ell(K)\) with \(M = K_1^U\) and \(F_U = M \cdot K^{(\infty)}\). Set \(M' := M(\mu_\ell)\) and \(F' := M' \cdot K^{(\infty)} = F_U(\mu_\ell)\). Because \(M'/M\) is abelian of degree \(d_0 \mid (\ell - 1)\) (coprime to \(\ell\)) and unramified outside \(\Sigma_M\), we have \(M' \cap F_U = M\), \(\operatorname{Gal}(F'/M') \cong \Gamma\), and \(M'_{\Sigma_{M'}} = M_{\Sigma_M}\). Thus \(H' := \operatorname{Gal}(M'_{\Sigma_{M'}}/F') \trianglelefteq H := \operatorname{Gal}(M_{\Sigma_M}/F_U)\) with quotient \(G_0 = \operatorname{Gal}(M'/M)\) of order \(d_0 \in \mathbb{Z}_\ell^\times\). Since \(H^i(G_0, \mathbb{Q}_\ell/\mathbb{Z}_\ell) = 0\) (\(i = 1, 2\)), inflation-restriction gives \(H^1(H, \mathbb{Q}_\ell/\mathbb{Z}_\ell) \xrightarrow{\sim} H^1(H', \mathbb{Q}_\ell/\mathbb{Z}_\ell)^{G_0}\), so by duality \(P_{U,\Sigma_M} \cong (P'_{U,\Sigma_{M'}})_{G_0}\) is a \(\Lambda\)-module direct summand of \(P'_{U,\Sigma_{M'}} := \operatorname{Gal}((F')_{\Sigma_{M'}}^{\mathrm{ab},(\ell)}/F')\). Moreover, for each \(\mathfrak{w} \mid \ell\) of \(M'\) above \(\mathfrak{p} \mid \ell\) of \(K\), \(D_{\mathfrak{w}}(\Gamma)\) is open in \(D_{\mathfrak{p}}(\Gamma)\) and thus not contained in \(\langle\gamma\rangle\). Replacing \((M, F_U)\) by \((M', F')\) (which is valid because Lemma 2.3(1)--(2) holds for every open subgroup of \(B_K\)), we set \(F := F'\) and assume \(\mu_\ell \subset M\), so \(r_1(M) = 0\), \(\mu_{\ell^\infty} \subset F\), and \(\chi_{\mathrm{cyc},\ell}|_{G_M} = w|_{G_M}\).

Set \(\Gamma' := \langle\gamma\rangle \cong \mathbb{Z}_\ell\), choose a complement \(\Gamma^* \cong \mathbb{Z}_\ell^d\) (\(d := r - 1 \ge 1\)) with \(\Gamma = \Gamma' \times \Gamma^*\), and put \(E := F^{\Gamma'}\) and \(\overline{\Lambda} := \mathbb{Z}_\ell[[\Gamma^*]] \cong \Lambda/\mathfrak{P}_\gamma\) (via \(\gamma \mapsto w(\gamma)\)). Set \(X := P_{U,\Sigma_M}\) (for the replaced field \(M\)) and \(Y := X/f_\gamma X\). Localizing \(0 \to X[f_\gamma] \to X \xrightarrow{\times f_\gamma} X \to Y \to 0\) at the discrete valuation ring \(\Lambda_{\mathfrak{P}_\gamma}\) (using \(\operatorname{rank}_\Lambda(X) = r_2(M)\) from Lemma 2.3(2)) gives
\[\operatorname{rank}_{\overline{\Lambda}}(X[f_\gamma]) = \operatorname{rank}_{\overline{\Lambda}}(Y) - r_2(M). \tag{3.5}\]

Under the contragredient left \(\Gamma\)-action \((g \cdot \phi)(x) = \phi(g^{-1}xg)\) on \(X^\vee = H^1(G_{F,\Sigma_M}, \mathbb{Q}_\ell/\mathbb{Z}_\ell)\), the dual of \(Y = X/(\gamma - w(\gamma))X\) is \(Y^\vee = H^1(G_{F,\Sigma_M}, \mathbb{Q}_\ell/\mathbb{Z}_\ell)[\gamma - w(\gamma)^{-1}]\). Twisting by \(\chi_{\mathrm{cyc},\ell}|_{G_M} = w|_{G_M}\) identifies the underlying abelian group of \(Y^\vee\) with \(H^1(G_{F,\Sigma_M}, \mu_{\ell^\infty})^{\Gamma'}\), with the Galois action of \(\gamma^* \in \Gamma^*\) equal to \(w(\gamma^*)\) times its contragredient action on \(Y^\vee\). Applying inflation-restriction to \(1 \to G_{F,\Sigma_M} \to G_{E,\Sigma_M} \to \Gamma' \to 1\) with coefficients in \(\mu_{\ell^\infty}\), we have \(H^2(\Gamma', \mu_{\ell^\infty}) = 0\) (since \(\operatorname{cd}_\ell(\Gamma') = 1\)) and \(H^1(\Gamma', \mu_{\ell^\infty}) = \mu_{\ell^\infty}/(w(\gamma) - 1)\mu_{\ell^\infty} = 0\) (since \(w(\gamma) \neq 1\) and \(\mu_{\ell^\infty}\) is divisible). Hence inflation yields a \(\Gamma^*\)-equivariant isomorphism \(H^1(G_{E,\Sigma_M}, \mu_{\ell^\infty}) \xrightarrow{\sim} H^1(G_{F,\Sigma_M}, \mu_{\ell^\infty})^{\Gamma'}\). Taking Pontryagin duals, for \(Z := H^1(G_{E,\Sigma_M}, \mu_{\ell^\infty})^\vee\) (identified with \(Y\) as an abelian group), the contragredient relation \(\phi((\gamma^*)^{-1} \cdot_Z y) = (\gamma^* \cdot_{Z^\vee} \phi)(y) = \phi(w(\gamma^*)(\gamma^*)^{-1} \cdot_Y y)\) gives \(\gamma^* \cdot_Z y = w(\gamma^*)^{-1}\gamma^* \cdot_Y y\). Thus \(Z\) is obtained from \(Y\) by twisting along the continuous ring automorphism \(\sigma_w^{-1} : \overline{\Lambda} \xrightarrow{\sim} \overline{\Lambda}\), \(\gamma^* \mapsto w(\gamma^*)^{-1}\gamma^*\), so \(Z\) is finitely generated over \(\overline{\Lambda}\) with \(\operatorname{rank}_{\overline{\Lambda}}(Z) = \operatorname{rank}_{\overline{\Lambda}}(Y)\).

For each \(n \ge 0\), set \(\overline{\Gamma}_n := (\Gamma^*)^{\ell^n}\) and \(E_n := E^{\overline{\Gamma}_n}\) (\([E_n : M] = \ell^{dn}\)). Because \(w(\gamma) \neq 1\), \(\mu_{\ell^\infty}(E) = \mu_{\ell^\infty}[w(\gamma) - 1]\) is finite, so both \(H^1(\overline{\Gamma}_n, \mu_{\ell^\infty}(E))\) and \(H^2(\overline{\Gamma}_n, \mu_{\ell^\infty}(E))\) are finite. Inflation-restriction for \(E/E_n\), Kummer theory on \(E_n\), finiteness of \(\operatorname{Cl}_{\Sigma_M}(E_n)\), and Dirichlet's \(S\)-unit theorem (with \(r_1(E_n) = 0\)) give
\[\operatorname{rank}_{\mathbb{Z}_\ell}(Z_{\overline{\Gamma}_n}) = \operatorname{corank}_{\mathbb{Z}_\ell} H^1(G_{E_n,\Sigma_M}, \mu_{\ell^\infty}) = \operatorname{rank}_{\mathbb{Z}}(\mathcal{O}_{E_n,\Sigma_M}^\times) = r_2(M)\ell^{dn} + g_\ell(E_n) - 1,\]
where \(g_\ell(E_n)\) is the number of primes of \(E_n\) above \(\ell\). By Lemma 2.2(2), the \(\overline{\Lambda}\)-rank of \(Z\) is given by \(\lim_{n \to \infty} \ell^{-dn} \operatorname{rank}_{\mathbb{Z}_\ell}(Z_{\overline{\Gamma}_n})\). Since \(D_{\mathfrak{w}}(\Gamma) \not\subseteq \langle\gamma\rangle\) for every \(\mathfrak{w} \mid \ell\) of \(M\), the image \(D_{\mathfrak{w}}(\Gamma^*)\) of \(D_{\mathfrak{w}}(\Gamma)\) in \(\Gamma/\Gamma' \cong \Gamma^*\) has \(\mathbb{Z}_\ell\)-rank at least \(1\), so the index \([\Gamma^* : \overline{\Gamma}_n \cdot D_{\mathfrak{w}}(\Gamma^*)]\) is \(O(\ell^{(d-1)n})\) and hence \(\lim_{n \to \infty} \ell^{-dn} g_\ell(E_n) = 0\). Therefore \(\operatorname{rank}_{\overline{\Lambda}}(Y) = \operatorname{rank}_{\overline{\Lambda}}(Z) = r_2(M)\), and (3.5) yields \(\operatorname{rank}_{\overline{\Lambda}}(X[f_\gamma]) = 0\), proving (3.3).

Finally, applying \((-)[f_\gamma]\) to (2.2) and localizing at \(\mathfrak{P}_\gamma\) yields \((J_U[f_\gamma])_{\mathfrak{P}_\gamma} \xrightarrow{\sim} (P_U[f_\gamma])_{\mathfrak{P}_\gamma}\). Because \((-)[f_\gamma]\) commutes with arbitrary products and \(J_{U,\mathfrak{p}}[f_\gamma] = 0\) for \(\mathfrak{p} \notin \mathfrak{S}_K(\gamma)\) by Lemma 3.1(2), when \(\mathfrak{S}_K(\gamma)\) is finite we have \(J_U[f_\gamma] = \bigoplus_{\mathfrak{p} \in \mathfrak{S}_K(\gamma)} J_{U,\mathfrak{p}}[f_\gamma]\), and Lemma 3.1(2) gives (3.4).
\end{proof}

\section{\texorpdfstring{Self-Adjoint Hecke Idempotents and Uniform Prime-Fiber Finiteness}{Self-Adjoint Hecke Idempotents and Uniform Prime-Fiber Finiteness}}

Let \(K\) be a number field of degree \(n = [K : \mathbb{Q}]\) and \(\ell\) an odd prime with \(r = r_\ell(K) \ge 2\). Let \(\widetilde{K}/\mathbb{Q}\) be the Galois closure of \(K\) inside \(\overline{\mathbb{Q}}\), with \(G = \operatorname{Gal}(\widetilde{K}/\mathbb{Q})\) and \(H = \operatorname{Gal}(\widetilde{K}/K)\). Fix an embedding \(\overline{\mathbb{Q}} \hookrightarrow \mathbb{C}_\ell\), identifying \(\operatorname{Hom}(K, \mathbb{C}_\ell)\) with \(G/H = \{g_1 H, \dots, g_n H\}\) via \(\sigma_j := g_j|_K\).

\subsection{\texorpdfstring{Matrix Rank Bound from Waldschmidt \cite[{Th\'eor\`eme 1.1.p}]{Wal81}}{Matrix Rank Bound from Waldschmidt [Wal81, Th\'eor\`eme 1.1.p]}}

Let \(\log_\ell : \mathbb{C}_\ell^\times \to \mathbb{C}_\ell\) be the Iwasawa \(\ell\)-adic logarithm (\(\log_\ell(\ell) = 0\)), and let \(\mathscr{L}_\ell := \{\log_\ell(\alpha) \mid \alpha \in \overline{\mathbb{Q}}^\times \subset \mathbb{C}_\ell^\times\}\).

\begin{stmt}{Lemma 4.1}
\emph{Let \(k, m \ge 1\), and let \(M = (\log_\ell(\alpha_{ij})) \in M_{k \times m}(\mathscr{L}_\ell)\) with \(\alpha_{ij} \in \overline{\mathbb{Q}}^\times \cap \mathcal{O}_{\mathbb{C}_\ell}^\times\). Suppose that for all \(d \in \mathbb{Q}^k \setminus \{0\}\) and \(c \in \mathbb{Q}^m \setminus \{0\}\),}
\[d^T M c = \sum_{i=1}^k \sum_{j=1}^m d_i c_j \log_\ell(\alpha_{ij}) \;\neq\; 0. \tag{4.1}\]
\emph{Then \(R := \operatorname{rank}_{\mathbb{C}_\ell}(M) \ge \frac{km}{k + m}\). In particular, if \(R \le m - t\) (\(1 \le t \le m - 1\)), then \(k \le \frac{m(m - t)}{t}\).}
\end{stmt}

\begin{proof}
Suppose for contradiction that \(km > R(k + m)\) (note \(R \ge 1\) by (4.1)). Let \(F_0 := \mathbb{Q}_\ell(\{\alpha_{ij}\}) \subset \mathbb{C}_\ell\), a finite (hence locally compact) extension of \(\mathbb{Q}_\ell\). Since \(\log_\ell(\mathcal{O}_{F_0}^\times) \subset F_0\), every entry of \(M\) lies in \(F_0\), so \(\operatorname{rank}_{F_0}(M) = R\) and we may factor \(M = AB^T\) over \(F_0\) with rows \(x_1, \dots, x_k \in F_0^R\) of \(A\) and \(y_1, \dots, y_m \in F_0^R\) of \(B\), satisfying \(\langle x_i, y_j \rangle = \log_\ell(\alpha_{ij})\). Let \(\mathcal{D}_\ell := \{z \in F_0 \mid v_\ell(z) > 1/(\ell - 1)\}\) be the convergence domain of \(\exp_\ell\) in \(F_0\). Choosing \(N \in \mathbb{Z}_{>0}\) with \(\alpha_{ij}^N \in 1 + \ell\mathcal{O}_{F_0} \subset 1 + \mathcal{D}_\ell\) and replacing \(x_i\) by \(Nx_i\) ensures \(\langle x_i, y_j \rangle = \log_\ell(\alpha_{ij}^N) \in \mathcal{D}_\ell\) and \(\exp_\ell\langle x_i, y_j \rangle = \alpha_{ij}^N \in \overline{\mathbb{Q}}^\times\).

Set \(X := \sum_{i=1}^k \mathbb{Z} x_i\) and \(Y := \sum_{j=1}^m \mathbb{Z} y_j\) in \(F_0^R\). By (4.1), \(\operatorname{rank}_{\mathbb{Z}}(X) = k\) and \(\operatorname{rank}_{\mathbb{Z}}(Y) = m\), with \(\langle X, Y \rangle \subset \mathcal{D}_\ell\) and \(\exp_\ell\langle X, Y \rangle \subset \overline{\mathbb{Q}}^\times\). Since \(km > R(k + m)\), Waldschmidt's \(p\)-adic theorem \cite[{Deuxi\`eme Partie, \S{}1, Th\'eor\`eme 1.1.p, p. 118}]{Wal81} (building on \cite{Mas81}, applied over the locally compact field \(F_0\)) gives direct sum decompositions \(X = X_1 \oplus X_2\) and \(Y = Y_1 \oplus Y_2\) with \(\langle X_1, Y_2 \rangle = 0\) and, setting \(k_1 := \operatorname{rank}(X_1)\), \(m_1 := \operatorname{rank}(Y_1)\), \(R_1 := \dim_{F_0}(F_0 X_1)\),
\[\frac{k_1}{R_1} > \frac{k}{R} \qquad \text{and} \qquad m_1 k_1 \le R_1(m_1 + k_1).\]
Thus \(k_1 > 0\) (\(X_1 \neq 0\)). If \(Y_2 = 0\), then \(m_1 = m\) and \(\frac{m}{m + k} \le \frac{m}{m + k_1} \le \frac{R_1}{k_1} < \frac{R}{k}\), contradicting \(km > R(k + m)\). Hence \(Y_2 \neq 0\) as well. Picking any nonzero \(x = \sum_i d_i x_i \in X_1\) and \(y = \sum_j c_j y_j \in Y_2\) yields \(N\,d^T M c = \langle x, y \rangle = 0\) (hence \(d^T M c = 0\) since \(N > 0\)), contradicting (4.1).
\end{proof}

\subsection{\texorpdfstring{Logarithmic Embedding and Self-Adjoint Hecke Idempotents}{Logarithmic Embedding and Self-Adjoint Hecke Idempotents}}

Identify \(K \otimes_{\mathbb{Q}} \mathbb{C}_\ell = \mathbb{C}_\ell[G/H]\) and \(\widetilde{K} \otimes_{\mathbb{Q}} \mathbb{C}_\ell = \mathbb{C}_\ell[G]\), with \(\iota : \mathbb{C}_\ell[G/H] \hookrightarrow \mathbb{C}_\ell[G]\) the embedding as right-\(H\)-invariant functions on \(G\) (\(\iota(f)(g) := f(gH)\)). For \(\alpha \in K^\times\) whose \(\ell\)-adic images lie in \(\mathcal{O}_{\mathbb{C}_\ell}^\times\), set \(v(\alpha) := (\log_\ell(\sigma_j(\alpha)))_{j=1}^n \in \mathbb{C}_\ell[G/H]\). Similarly, for any \(\tilde{\alpha} \in \widetilde{K}^\times\) whose \(\ell\)-adic images lie in \(\mathcal{O}_{\mathbb{C}_\ell}^\times\), define \(\tilde{v}(\tilde{\alpha}) := (\log_\ell(g(\tilde{\alpha})))_{g \in G} \in \mathbb{C}_\ell[G]\) (so \(\tilde{v}(\alpha) = \iota(v(\alpha))\) for \(\alpha \in K^\times\)). Put \(V_{\mathcal{U}} := \operatorname{span}_{\mathbb{C}_\ell}\{v(u) \mid u \in \mathcal{O}_K^\times\}\) and \(\widetilde{V}_{\mathcal{U}} := \operatorname{span}_{\mathbb{C}_\ell}\{\tilde{v}(u) \mid u \in \mathcal{O}_{\widetilde{K}}^\times\}\).

By global class field theory, the local-unit quotient \(\big((\prod_{\mathfrak{p} \mid \ell} \mathcal{O}_{K,\mathfrak{p}}^\times) / \overline{\mathcal{O}_K^\times}\big)/\mathrm{tor}\) (where \(\overline{\mathcal{O}_K^\times}\) is the closure of the diagonal image of \(\mathcal{O}_K^\times\) in \(\prod_{\mathfrak{p} \mid \ell} \mathcal{O}_{K,\mathfrak{p}}^\times\)) embeds into \(\Gamma_\ell(K)\) with finite cokernel (bounded by the class number \(h_K\)). Consequently, \(\operatorname{rank}_{\mathbb{Z}_\ell}(\overline{\mathcal{O}_K^\times}) = n - r\) unconditionally (without assuming Leopoldt's conjecture). Since \(\log_\ell\) has finite kernel on \(\prod_{\mathfrak{p} \mid \ell} \mathcal{O}_{K,\mathfrak{p}}^\times\) and \(\mathbb{C}_\ell\) is flat over \(\mathbb{Z}_\ell\), tensoring with \(\mathbb{C}_\ell\) preserves \(\mathbb{Z}_\ell\)-rank and induces an isomorphism
\[W := \Gamma_\ell(K) \otimes_{\mathbb{Z}_\ell} \mathbb{C}_\ell \;\xrightarrow{\;\sim\;}\; \mathbb{C}_\ell[G/H]/V_{\mathcal{U}}, \qquad d_{\mathcal{U}} := \dim_{\mathbb{C}_\ell}(V_{\mathcal{U}}) = \operatorname{rank}_{\mathbb{Z}_\ell}(\overline{\mathcal{O}_K^\times}) = n - r \le n - 2, \tag{4.2}\]
mapping \(\gamma_{\mathfrak{p}}\) (for \(\mathfrak{p} \nmid \ell\) with \(\mathfrak{p}^{h_K} = (\alpha_{\mathfrak{p}})\)) to \(\pm \frac{1}{h_K} v(\alpha_{\mathfrak{p}}) \bmod V_{\mathcal{U}}\). Put \(\widetilde{W} := \mathbb{C}_\ell[G]/\widetilde{V}_{\mathcal{U}}\).

\begin{stmt}{Lemma 4.2}
\emph{The induced map \(\bar{\iota} : W \hookrightarrow \widetilde{W}\) is injective, i.e., \(\iota(\mathbb{C}_\ell[G/H]) \cap \widetilde{V}_{\mathcal{U}} = \iota(V_{\mathcal{U}})\).}
\end{stmt}

\begin{proof}
Define the right-\(H\)-averaging map \(\pi_H : \mathbb{C}_\ell[G] \to \mathbb{C}_\ell[G/H]\) by \((\pi_H f)(gH) := \frac{1}{|H|} \sum_{h \in H} f(gh)\). Then \(\pi_H \circ \iota = \operatorname{id}_{\mathbb{C}_\ell[G/H]}\), and for every \(u \in \mathcal{O}_{\widetilde{K}}^\times\) we have \(\pi_H(\tilde{v}(u)) = \frac{1}{|H|} v(N_{\widetilde{K}/K}(u)) \in V_{\mathcal{U}}\), whence \(\pi_H(\widetilde{V}_{\mathcal{U}}) \subseteq V_{\mathcal{U}}\). Thus if \(\iota(w) \in \widetilde{V}_{\mathcal{U}}\), then \(w = \pi_H(\iota(w)) \in V_{\mathcal{U}}\).
\end{proof}

For each subgroup \(D \le G\), define the left \(G\)-equivariant \(\mathbb{Q}\)-linear map \(\Phi_{H,D} : \mathbb{Q}[G/H] \to \mathbb{Q}[G/D]\) by \(\Phi_{H,D}(e_{g H}) := \sum_{x D \in g H D / D} e_{x D}\), and set \(K_{H,D} := \ker(\Phi_{H,D})\) and \(m_D := \operatorname{rank}_{\mathbb{Q}}(\Phi_{H,D}) = n - \dim_{\mathbb{Q}}(K_{H,D})\). If \(\mathfrak{q} \in \mathrm{Primes}_K \setminus \Sigma_K\) lies over a rational prime \(q \nmid d_{\widetilde{K}}\) and \(\mathfrak{Q} \mid \mathfrak{q}\) is a prime of \(\widetilde{K}\) with decomposition group \(D := D_{\mathfrak{Q}}(\widetilde{K}/\mathbb{Q}) \le G\), then identifying primes of \(\widetilde{K}\) above \(q\) with \(G/D\) via \(g D \leftrightarrow g(\mathfrak{Q})\), the prime-ideal divisor of \(\sigma_j(\mathfrak{q})\mathcal{O}_{\widetilde{K}} = g_j(\mathfrak{q}\mathcal{O}_{\widetilde{K}})\) is precisely \(\Phi_{H,D}(e_{g_j H})\).

For \(c = \sum_{j=1}^n c_j e_{g_j H} \in \mathbb{Q}[G/H]\), define the right-translation operator \(\gamma_c := \sum_{j=1}^n c_j g_j \in \mathbb{Q}[G]\) on \(\mathbb{C}_\ell[G]\) by \((f \cdot \gamma_c)(x) := \sum_j c_j f(x g_j)\).

\begin{stmt}{Lemma 4.3}[{Self-adjoint Hecke idempotent dichotomy}]
\emph{For any \(D \le G\), the \(\mathbb{C}_\ell\)-subspace}
\[W_{H,D} := \Big\{ \bar{w} \in W \;\Big|\; \iota(w) \cdot \gamma_c \in \widetilde{V}_{\mathcal{U}} \;\;\forall\, c \in K_{H,D} \Big\} \;\subseteq\; W\]
\emph{is well-defined, and:}

\begin{enumerate}
\tightlist
\item
  \emph{For every unramified prime \(\mathfrak{q} \in \mathrm{Primes}_K \setminus \Sigma_K\) of decomposition type \(D\), \(\overline{v(\alpha_{\mathfrak{q}})} \in W_{H,D}\).}
\item
  \emph{If \(W_{H,D} = W\), then \(K_{H,D} \otimes_{\mathbb{Q}} \mathbb{C}_\ell \subseteq V_{\mathcal{U}}\) inside \(\mathbb{C}_\ell[G/H]\).}
\end{enumerate}
\end{stmt}

\begin{proof}
Well-definedness follows because for \(u \in \mathcal{O}_K^\times\) and \(c \in \mathbb{Z}[G/H]\), \(\tilde{u} := \prod_j g_j(u)^{c_j} \in \mathcal{O}_{\widetilde{K}}^\times\) satisfies \(\iota(v(u)) \cdot \gamma_c = \tilde{v}(\tilde{u}) \in \widetilde{V}_{\mathcal{U}}\).

(1) If \(c \in K_{H,D} \cap \mathbb{Z}[G/H]\), then \(\Phi_{H,D}(c) = 0\) implies \(\prod_j g_j(\mathfrak{q})^{c_j} \mathcal{O}_{\widetilde{K}} = \mathcal{O}_{\widetilde{K}}\), so \(\beta := \prod_j g_j(\alpha_{\mathfrak{q}})^{c_j} \in \mathcal{O}_{\widetilde{K}}^\times\) and \(\iota(v(\alpha_{\mathfrak{q}})) \cdot \gamma_c = \tilde{v}(\beta) \in \widetilde{V}_{\mathcal{U}}\).

(2) Assume \(W_{H,D} = W\). Let \(\Pi : \mathbb{Q}[G/H] \to K_{H,D}\) be the \(G\)-equivariant orthogonal projection with respect to the standard \(G\)-invariant inner product \(\langle e_{g_1 H}, e_{g_2 H} \rangle = \delta_{g_1 H, g_2 H}\), and set \(c_0 := \Pi(e_H) \in K_{H,D}\). Viewing \(c_0\) as a right-\(H\)-invariant function \(c_0(g) = \langle c_0, e_{gH} \rangle\) on \(G\):
- \(c_0(g) = \langle \Pi(e_H), e_{gH} \rangle = \langle e_H, g \cdot \Pi(e_H) \rangle = \langle e_{g^{-1}H}, c_0 \rangle = c_0(g^{-1})\) for all \(g \in G\);
- for any \(v = \sum_j a_j e_{g_j H} \in K_{H,D}\), \(v = \Pi(v) = \sum_j a_j (g_j \cdot c_0)\), so \(\{g_0 \cdot c_0 \mid g_0 \in G\}\) spans \(K_{H,D}\).

For any \(g_0, x \in G\), evaluating \(\iota(e_{g_0 H}) \cdot \gamma_{c_0}\) at \(x\) picks out the unique coset \(g_j H = x^{-1} g_0 H\), giving
\[(\iota(e_{g_0 H}) \cdot \gamma_{c_0})(x) = c_0(x^{-1} g_0) = c_0(g_0^{-1} x) = (g_0 \cdot c_0)(x).\]
Since \(W_{H,D} = W\), \(\iota(g_0 \cdot c_0) = \iota(e_{g_0 H}) \cdot \gamma_{c_0} \in \widetilde{V}_{\mathcal{U}}\), so Lemma 4.2 gives \(g_0 \cdot c_0 \in V_{\mathcal{U}}\) for all \(g_0 \in G\). Hence \(K_{H,D} \otimes_{\mathbb{Q}} \mathbb{C}_\ell \subseteq V_{\mathcal{U}}\).
\end{proof}

\subsection{\texorpdfstring{Uniform Finite-Fiber Theorem}{Uniform Finite-Fiber Theorem}}

Define the finite union of proper \(\mathbb{C}_\ell\)-subspaces
\[\mathcal{W}_{\mathrm{bad}}(K) := \bigcup_{\substack{D \le G \\ W_{H,D} \subsetneq W}} W_{H,D} \;\subsetneq\; W.\]

\begin{stmt}{Theorem 4.4}
\emph{Let \(K\) be a number field of degree \(n\) and \(\ell\) an odd prime with \(r = r_\ell(K) \ge 2\).}

\begin{enumerate}
\tightlist
\item
  \emph{There is a constant \(C_K \ge 1\) depending only on \(K\) such that for every \(\gamma \in \Gamma_\ell(K)^{\mathrm{prim}}\) whose image in \(W\) lies outside \(\mathcal{W}_{\mathrm{bad}}(K)\), we have \(|\mathfrak{S}_K(\gamma)| \le C_K\).}
\item
  \emph{For \textbf{any} proper \(\mathbb{C}_\ell\)-subspace \(E \subsetneq W\), at most \(n(n - 1)\) rational primes \(p \neq \ell\) splitting completely in \(\widetilde{K}\) can have a prime \(\mathfrak{p} \mid p\) of \(K\) whose Frobenius image in \(W\) lies in \(E\).}
\end{enumerate}
\end{stmt}

\begin{proof}
(1) Let \(\gamma \in \Gamma_\ell(K)^{\mathrm{prim}}\) have image \(\bar{w}_0 \in W \setminus \mathcal{W}_{\mathrm{bad}}(K)\) with lift \(w_0 \in \mathbb{C}_\ell[G/H]\). Any prime \(\mathfrak{q} \in \mathfrak{S}_K(\gamma)\) either divides \(d_{\widetilde{K}}\) (at most \(n \cdot \omega(d_{\widetilde{K}})\) primes) or is unramified of some type \(D \le G\). If at least one unramified \(\mathfrak{q} \in \mathfrak{S}_K(\gamma)\) of type \(D\) exists, Lemma 4.3(1) gives \(\bar{w}_0 \in W_{H,D}\), so \(\bar{w}_0 \notin \mathcal{W}_{\mathrm{bad}}(K)\) forces \(W_{H,D} = W\), and hence \(K_{H,D} \otimes_{\mathbb{Q}} \mathbb{C}_\ell \subseteq V_{\mathcal{U}}\) by Lemma 4.3(2).

Set \(m := m_D = n - \dim_{\mathbb{Q}}(K_{H,D})\). Since \(K_{H,D} \otimes_{\mathbb{Q}} \mathbb{C}_\ell \subseteq V_{\mathcal{U}}\) and \(\dim_{\mathbb{C}_\ell}(V_{\mathcal{U}}) = n - r\) by (4.2), we have \(n - m = \dim_{\mathbb{Q}}(K_{H,D}) \le n - r\), whence \(m \ge r \ge 2\) (so \(t := r - 1\) satisfies \(1 \le t \le m - 1\)). Choose an integral basis \(e'_1, \dots, e'_m\) of \(K_{H,D}^\perp \subseteq \mathbb{Q}[G/H]\), and let \(P_1 : \mathbb{C}_\ell[G/H] \to \mathbb{C}_\ell^m\) be \(P_1(v) := (\langle e'_1, v \rangle, \dots, \langle e'_m, v \rangle)\). Then \(\ker(P_1) = K_{H,D} \otimes_{\mathbb{Q}} \mathbb{C}_\ell \subseteq V_{\mathcal{U}}\), so by (4.2),
\[\dim_{\mathbb{C}_\ell}\big(P_1(\mathbb{C}_\ell w_0 + V_{\mathcal{U}})\big) \le (n - r) - (n - m) + 1 = m - (r - 1) \le m - 1.\]
Let \(\mathfrak{q}_1, \dots, \mathfrak{q}_k \in \mathfrak{S}_K(\gamma)\) be unramified of type \(D\) over distinct rational primes \(q_1, \dots, q_k \nmid \ell d_{\widetilde{K}}\), and let \(M_0 \in M_{k \times m}(\mathscr{L}_\ell)\) have \(i\)-th row \(P_1(v(\alpha_{\mathfrak{q}_i}))\). Then \(\operatorname{rank}_{\mathbb{C}_\ell}(M_0) \le m - (r - 1) \le m - 1\). For any \(d \in \mathbb{Z}^k \setminus \{0\}\) and \(a \in \mathbb{Z}^m \setminus \{0\}\), \(c := \sum_b a_b e'_b \in K_{H,D}^\perp \setminus \{0\}\) satisfies \(\Phi_{H,D}(c) \neq 0\); picking \(i_0\) with \(d_{i_0} \neq 0\), the element \(\beta := \prod_{i,j} g_j(\alpha_{\mathfrak{q}_i})^{d_i c_j} \in \widetilde{K}^\times \cap \mathcal{O}_{\mathbb{C}_\ell}^\times\) has nonzero prime-ideal valuation vector \(h_K d_{i_0} \Phi_{H,D}(c) \neq 0\) above \(q_{i_0} \neq \ell\), so \(\beta\) is not a root of unity. Since \(\ker(\log_\ell|_{\mathcal{O}_{\mathbb{C}_\ell}^\times})\) consists solely of roots of unity, we have \(d^T M_0 a = \log_\ell(\beta) \neq 0\). Applying Lemma 4.1 with \(t = r - 1 \in [1, m - 1]\) gives \(k \le m(m - 1) \le n(n - 1)\). Summing over all \(D \le G\) (each rational prime having at most \(n\) primes of \(K\) above it) yields \(|\mathfrak{S}_K(\gamma)| \le C_K := n\omega(d_{\widetilde{K}}) + n^2(n - 1)|\operatorname{Sub}(G)|\).

(2) Let \(\widetilde{E} \subsetneq \mathbb{C}_\ell[G/H]\) be the preimage of \(E \subsetneq W\), so \(\dim_{\mathbb{C}_\ell}(\widetilde{E}) \le n - 1\). For primes \(\mathfrak{p}_1, \dots, \mathfrak{p}_k\) over distinct rational primes \(p_i \neq \ell\) splitting completely in \(\widetilde{K}\) (\(D = \{1\}\), \(K_{H,\{1\}} = 0\), \(m = n\)) with \(v(\alpha_{\mathfrak{p}_i}) \in \widetilde{E}\), the \(k \times n\) matrix \(M_0 = (\log_\ell(\sigma_j(\alpha_{\mathfrak{p}_i})))\) has rank \(\le n - 1\) and satisfies (4.1), so Lemma 4.1 gives \(k \le n(n - 1)\).
\end{proof}

\section{\texorpdfstring{Subgroup-Covering Uniqueness and Pro-\(q\) Local Recovery}{Subgroup-Covering Uniqueness and Pro-q Local Recovery}}

\begin{stmt}{Lemma 5.1}
\emph{Let \(C \ge 1\), let \(\Delta\) be a finite abelian group all of whose prime divisors exceed \(C\), let \(k \le C\), let \(H_1, \dots, H_k\) and \(H'_1, \dots, H'_k\) be subgroups of \(\Delta\), and let \(F_1\) be a field of characteristic \(0\). If \(\bigoplus_{i=1}^k \operatorname{Ind}_{H_i}^\Delta F_1 \cong \bigoplus_{j=1}^k \operatorname{Ind}_{H'_j}^\Delta F_1\) as \(F_1[\Delta]\)-modules, then \(\{H_1, \dots, H_k\} = \{H'_1, \dots, H'_k\}\) as multisets.}
\end{stmt}

\begin{proof}
Passing to \(\overline{F}_1\) and comparing multiplicities of characters \(\chi \in \widehat{\Delta}\) gives \(\sum_{i=1}^k \mathbf{1}_{A_i} = \sum_{j=1}^k \mathbf{1}_{B_j}\), where \(A_i = H_i^\perp\) and \(B_j = (H'_j)^\perp\). We induct on \(k\). For \(k \ge 1\), pick \(M\) of maximal order among \(\{A_i, B_j\}\), say \(M = A_1\). If \(M \notin \{B_1, \dots, B_k\}\), then each \(M \cap B_j\) is a proper subgroup of \(M\), hence has index \(\ge p_{\min}(\Delta) \ge k + 1\), so \(|\bigcup_{j=1}^k (M \cap B_j)| \le \frac{k}{k+1}|M| < |M|\). Evaluating the indicator sum at any \(x \in M \setminus \bigcup_j B_j\) gives \(\ge 1 = 0\), a contradiction. Thus \(M = B_{j_0}\); cancel \(\mathbf{1}_M\) and conclude by induction and duality.
\end{proof}

Now let \(\tau_2 : G_K^2 \xrightarrow{\sim} G_L^2\) with \(r_\ell(K) = r_\ell(L) \ge 2\) (\(\ell\) odd) and \(n = [K : \mathbb{Q}] = [L : \mathbb{Q}]\) (Theorem A), inducing \(\tau_1 : B_K \xrightarrow{\sim} B_L\), \(\tau_\Gamma : \Gamma_\ell(K) \xrightarrow{\sim} \Gamma_\ell(L)\) (preserving \(w_\ell\) by Proposition 2.5), and \(\tau_W : W_K \xrightarrow{\sim} W_L\). Put \(C := \max(C_K, C_L, \ell)\), and let \(\mathcal{G}_\ell(K, L)\) be the set of all \(\gamma \in \Gamma_\ell(K)^{\mathrm{prim}}\) such that: (i) \(w_\ell(\gamma) \neq 1\); (ii) \(\mathbb{Z}_\ell\gamma \notin \mathcal{E}_\ell^{\mathrm{loc}}(K)\) and \(\mathbb{Z}_\ell\tau_\Gamma(\gamma) \notin \mathcal{E}_\ell^{\mathrm{loc}}(L)\); (iii) the image of \(\gamma\) in \(W_K\) lies outside \(\mathcal{W}_{\mathrm{bad}}(K) \cup \tau_W^{-1}(\mathcal{W}_{\mathrm{bad}}(L))\); and (iv) \(\mathfrak{S}_K(\gamma) \neq \emptyset\).

\begin{stmt}{Proposition 5.2}
\emph{For every \(\gamma \in \mathcal{G}_\ell(K, L)\), we have \(1 \le |\mathfrak{S}_K(\gamma)| = |\mathfrak{S}_L(\tau_\Gamma(\gamma))| \le C\), and there exists a bijection \(\phi_\gamma : \mathfrak{S}_K(\gamma) \xrightarrow{\sim} \mathfrak{S}_L(\tau_\Gamma(\gamma))\) such that for every prime \(q > C\) and every \(\mathfrak{p} \in \mathfrak{S}_K(\gamma)\),}
\[\tau_1^{(q)}\big(D_{\mathfrak{p}}^{(q)}\big) = D_{\phi_\gamma(\mathfrak{p})}^{(q)}. \tag{5.1}\]
\end{stmt}

\begin{proof}
Set \(\gamma' := \tau_\Gamma(\gamma)\). By Theorem 4.4(1), both fibers have size \(\le C\). Let \(\mathcal{U}_{>C}(K) \subseteq \mathcal{U}_\ell(K)\) be the cofiltered family of open subgroups \(U \subseteq B_K\) whose index \([B_K : U]\) has all prime divisors \(> C\). For every \(U \in \mathcal{U}_{>C}(K)\) with \(U' := \tau_1(U)\), Theorem 3.2 (eq. (3.4)) gives an isomorphism of \(\kappa(\mathfrak{P}_\gamma)[\Delta_U]\)-modules
\[\bigoplus_{\mathfrak{p} \in \mathfrak{S}_K(\gamma)} \operatorname{Ind}_{D_{\mathfrak{p}}(\Delta_U)}^{\Delta_U} \kappa(\mathfrak{P}_\gamma) \;\cong\; \bigoplus_{\mathfrak{q} \in \mathfrak{S}_L(\gamma')} \operatorname{Ind}_{\bar{\tau}_1^{-1}(D_{\mathfrak{q}}(\Delta_{U'}))}^{\Delta_U} \kappa(\mathfrak{P}_\gamma).\]
Taking \(U = B_K\) yields \(|\mathfrak{S}_K(\gamma)| = |\mathfrak{S}_L(\gamma')| =: k \in [1, C]\). For each \(U \in \mathcal{U}_{>C}(K)\), Lemma 5.1 shows that the finite set \(\mathcal{B}(U)\) of bijections \(\phi : \mathfrak{S}_K(\gamma) \xrightarrow{\sim} \mathfrak{S}_L(\gamma')\) satisfying \(\bar{\tau}_1(D_{\mathfrak{p}}(\Delta_U)) = D_{\phi(\mathfrak{p})}(\Delta_{U'})\) is nonempty. Since \(\mathcal{B}(U_1) \subseteq \mathcal{B}(U_2)\) whenever \(U_1 \subseteq U_2\) and all \(\mathcal{B}(U)\) are nonempty subsets of the finite set of all bijections \(\mathfrak{S}_K(\gamma) \xrightarrow{\sim} \mathfrak{S}_L(\gamma')\), the cofiltered intersection \(\bigcap_{U \in \mathcal{U}_{>C}(K)} \mathcal{B}(U)\) is nonempty; any \(\phi_\gamma\) in this intersection satisfies (5.1) upon passing to the inverse limit over \(q\)-power-index subgroups \(U \in \mathcal{U}_{>C}(K)\).
\end{proof}

\begin{stmt}{Corollary 5.3}
\emph{For \(\gamma \in \mathcal{G}_\ell(K, L)\) and \(\mathfrak{p} \in \mathfrak{S}_K(\gamma)\) with residue characteristic \(p_{\mathfrak{p}} > C\), put \(\mathfrak{q} := \phi_\gamma(\mathfrak{p})\). Then \(p_{\mathfrak{q}} = p_{\mathfrak{p}} =: p\), \([L_{\mathfrak{q}} : \mathbb{Q}_p] = [K_{\mathfrak{p}} : \mathbb{Q}_p]\), and \(\tau_1^{(q)}(I_{\mathfrak{p}}^{(q)}) = I_{\mathfrak{q}}^{(q)}\) for every prime \(q > C\) with \(q \neq p\).}
\end{stmt}

\begin{proof}
By the Grunwald--Wang theorem \cite[{Theorem 9.2.8}]{NSW08} (cf.~\cite{AT68}), for every odd prime \(q\) (never in the special case) the local-to-global map \((G_{K_{\mathfrak{p}}}^{\mathrm{ab}})^{(q)} \hookrightarrow (G_K^{\mathrm{ab}})^{(q)} = B_K^{(q)}\) is injective. By local class field theory, \(D_{\mathfrak{p}}^{(q)} \cong \mathbb{Z}_q \times (\kappa(\mathfrak{p})^\times)^{(q)}\) has \(\mathbb{Z}_q\)-rank \(1\) for odd \(q \neq p_{\mathfrak{p}}\), while \(D_{\mathfrak{p}}^{(p_{\mathfrak{p}})} \cong \mathbb{Z}_{p_{\mathfrak{p}}}^{[K_{\mathfrak{p}}:\mathbb{Q}_{p_{\mathfrak{p}}}]+1} \times \mu_{p_{\mathfrak{p}}^a}\) has \(\mathbb{Z}_{p_{\mathfrak{p}}}\)-rank \([K_{\mathfrak{p}}:\mathbb{Q}_{p_{\mathfrak{p}}}] + 1 \ge 2\). By (5.1), \(p_{\mathfrak{q}} = p_{\mathfrak{p}}\) and \([L_{\mathfrak{q}}:\mathbb{Q}_p] = [K_{\mathfrak{p}}:\mathbb{Q}_p]\). For \(q > C\) with \(q \neq p\), the wild inertia is pro-\(p\), so \(I_{\mathfrak{p}}^{(q)} = (\kappa(\mathfrak{p})^\times)^{(q)} = (D_{\mathfrak{p}}^{(q)})_{\mathrm{tor}}\) is the exact torsion subgroup of \(D_{\mathfrak{p}}^{(q)}\), which is preserved by \(\tau_1^{(q)}\).
\end{proof}

\section{\texorpdfstring{Proofs of Theorem B and Corollary C}{Proofs of Theorem B and Corollary C}}

Write \(\mathrm{Spl}(E_0)\) for the set of rational primes splitting completely in a number field \(E_0\), and \(S_1 \doteq S_2\) for equality up to a finite set. Note that every \(p \in \mathrm{Spl}(K(\mu_\ell))\) satisfies \(p \neq \ell\) (as \(\ell\) ramifies in \(\mathbb{Q}(\mu_\ell)\)) and \(p \in \mathrm{Spl}(K) = \mathrm{Spl}(\widetilde{K})\). Let \(\mathcal{P}_{\mathrm{exc}}(K)\) be the set of rational primes \(p \in \mathrm{Spl}(K(\mu_\ell))\) such that either \(p \le C\), \(p \mid d_K d_L\), or some \(\mathfrak{p} \mid p\) of \(K\) maps into \(\mathcal{W}_{\mathrm{bad}}(K) \cup \tau_W^{-1}(\mathcal{W}_{\mathrm{bad}}(L))\) or has Frobenius line in \(\mathcal{E}_\ell^{\mathrm{loc}}(K) \cup \tau_\Gamma^{-1}(\mathcal{E}_\ell^{\mathrm{loc}}(L))\). Since these form a finite family of proper \(\mathbb{C}_\ell\)-subspaces of \(W_K\) (as \(\dim W_K \ge 2\)), Theorem 4.4(2) implies \(\mathcal{P}_{\mathrm{exc}}(K)\) is finite, and symmetrically \(\mathcal{P}_{\mathrm{exc}}(L)\) is finite.

For every \(p \in \mathrm{Spl}(K(\mu_\ell)) \setminus \mathcal{P}_{\mathrm{exc}}(K)\), patching the bijections \(\phi_{\tilde{\gamma}_{\mathfrak{p}}}\) across the distinct lines \(\mathbb{Z}_\ell \tilde{\gamma}_{\mathfrak{p}}\) (distinct lines have disjoint fibers) defines an injective map \(\Phi_p : \{\mathfrak{p} \mid p \text{ in } K\} \to \{\mathfrak{q} \mid p \text{ in } L\}\) with \([L_{\Phi_p(\mathfrak{p})} : \mathbb{Q}_p] = 1\) (Corollary 5.3). Since the domain has size \(n = [L:\mathbb{Q}]\), \(\Phi_p\) is a bijection and \(p \in \mathrm{Spl}(L(\mu_\ell))\).

\needspace{5\baselineskip}

\begin{stmt}{Proposition 6.1}
\begin{enumerate}
\tightlist
\item
  \emph{\(\mathrm{Spl}(K(\mu_\ell)) \doteq \mathrm{Spl}(L(\mu_\ell))\), so \(\Omega := \widetilde{K(\mu_\ell)} = \widetilde{L(\mu_\ell)}\).}
\item
  \emph{For any prime \(q > C\) and any open \(q\)-power-index subgroup \(U \subseteq B_K\) with \(M = K_1^U\), \(U' := \tau_1(U)\), and \(N = L_1^{U'}\), we have \(\mathrm{Spl}(M(\mu_\ell)) \doteq \mathrm{Spl}(N(\mu_\ell))\), and hence \(\widetilde{M(\mu_\ell)} = \widetilde{N(\mu_\ell)}\).}
\end{enumerate}
\end{stmt}

\begin{proof}
Statement (1) follows from \(\mathrm{Spl}(K(\mu_\ell)) \setminus \mathcal{P}_{\mathrm{exc}}(K) \subseteq \mathrm{Spl}(L(\mu_\ell))\), symmetry, and Bauer's theorem \cite[{Satz I}]{Bau16}. For (2), if \(p \in \mathrm{Spl}(M(\mu_\ell)) \setminus (\mathcal{P}_{\mathrm{exc}}(K) \cup \{p' \mid d_M d_N\})\), then every \(\mathfrak{p}_i \mid p\) of \(K\) satisfies \(D_{\mathfrak{p}_i}^{(q)} \subseteq U^{(q)}\), so \(D_{\Phi_p(\mathfrak{p}_i)}^{(q)} = \tau_1^{(q)}(D_{\mathfrak{p}_i}^{(q)}) \subseteq \tau_1^{(q)}(U^{(q)}) = (U')^{(q)}\) for all \(i = 1, \dots, n\); thus \(p \in \mathrm{Spl}(N(\mu_\ell))\). Symmetry and Bauer's theorem \cite[{Satz I}]{Bau16} yield \(\widetilde{M(\mu_\ell)} = \widetilde{N(\mu_\ell)}\).
\end{proof}

Fix a rational prime \(q > \max(C, h_K, h_L, [\Omega : \mathbb{Q}])\).

\begin{stmt}{Lemma 6.2}
\emph{There exists a rational prime \(p_0 \notin \mathcal{P}_{\mathrm{exc}}(K) \cup \mathcal{P}_{\mathrm{exc}}(L)\) with \(p_0 > q\), \(p_0 \nmid d_K d_L\), splitting completely in \(\Omega(\mu_q, (\mathcal{O}_K^\times)^{1/q})\). For any prime \(\mathfrak{p}_0 \mid p_0\) of \(K\), there exists a cyclic degree-\(q\) extension \(M/K\) ramified at \(\mathfrak{p}_0\) and unramified at all other places of \(K\).}
\end{stmt}

\begin{proof}
By the Chebotarev density theorem, infinitely many rational primes split completely in the Galois closure of \(\Omega(\mu_q, (\mathcal{O}_K^\times)^{1/q})\); pick such a \(p_0\) outside the finite excluded set. For \(\mathfrak{p}_0 \mid p_0\) in \(K\), we have \(\kappa(\mathfrak{p}_0) \cong \mathbb{F}_{p_0}\), \(q \mid (p_0 - 1)\), and \(\operatorname{im}(\mathcal{O}_K^\times) \subseteq (\kappa(\mathfrak{p}_0)^\times)^q\). In the ray class exact sequence \(1 \to \kappa(\mathfrak{p}_0)^\times / \operatorname{im}(\mathcal{O}_K^\times) \to \operatorname{Gal}(K(\mathfrak{p}_0)/K) \to \operatorname{Cl}(K) \to 1\), since \(q \nmid h_K = |\operatorname{Cl}(K)|\), the \(q\)-Sylow subgroup of \(\kappa(\mathfrak{p}_0)^\times / \operatorname{im}(\mathcal{O}_K^\times)\) splits off as a direct factor and surjects onto \(\mathbb{Z}/q\mathbb{Z}\), giving the desired \(M/K\).
\end{proof}

\begin{proof}[Proof of Theorem B]
Let \(p_0\), \(\mathfrak{p}_0 \mid p_0\), and \(M/K\) be as in Lemma 6.2, with \(U := \operatorname{Gal}(K_1/M)\), \(U' := \tau_1(U)\), and \(N := L_1^{U'}\). By Proposition 6.1(2), \(\mathcal{E} := \widetilde{M(\mu_\ell)} = \widetilde{N(\mu_\ell)}\). Set \(G_\Omega := \operatorname{Gal}(\Omega/\mathbb{Q})\), \(H_K := \operatorname{Gal}(\Omega/K)\), \(H_L := \operatorname{Gal}(\Omega/L)\), and \(V := \operatorname{Gal}(\mathcal{E}/\Omega)\).

Because \(M/K\) is ramified only at \(\mathfrak{p}_0 \mid p_0\), \(\mathcal{E}/\Omega\) is unramified outside primes of \(\Omega\) above \(p_0\). Since \(N \cdot \Omega \subseteq \mathcal{E}\) and \(q \nmid [\Omega : \mathbb{Q}]\), \(N/L\) is unramified outside primes of \(L\) above \(p_0\). Moreover, since \(p_0 > q > C\), Corollary 5.3 gives \(\tau_1^{(q)}(I_{\mathfrak{p}'}^{(q)}) = I_{\Phi_{p_0}(\mathfrak{p}')}^{(q)}\) for every \(\mathfrak{p}' \mid p_0\) in \(K\). For \(\mathfrak{p}' \neq \mathfrak{p}_0\), \(I_{\mathfrak{p}'}^{(q)} \subseteq U^{(q)}\) implies \(I_{\Phi_{p_0}(\mathfrak{p}')}^{(q)} \subseteq (U')^{(q)}\), so \(N/L\) is unramified at \(\Phi_{p_0}(\mathfrak{p}')\). Because \(q \nmid h_L\) and \(q\) is odd, \(N/L\) cannot be everywhere unramified, so \(N/L\) is ramified at precisely the single prime \(\mathfrak{q}_0 := \Phi_{p_0}(\mathfrak{p}_0) \mid p_0\).

Since \(p_0\) splits completely in \(\Omega\), \(G_\Omega\) acts simply transitively on the set \(\mathcal{S}_{p_0}(\Omega)\) of primes of \(\Omega\) above \(p_0\). Fix \(\mathfrak{P}_0 \in \mathcal{S}_{p_0}(\Omega)\) above \(\mathfrak{p}_0\). Because \(q \nmid [\Omega : \mathbb{Q}]\), \(M \cdot \Omega/\Omega\) is cyclic of prime degree \(q\) ramified precisely at the nonempty \(H_K\)-orbit \(H_K \cdot \mathfrak{P}_0\). Hence the conjugates \(g(M \cdot \Omega)\) (\(g H_K \in G_\Omega/H_K\)) are cyclic degree-\(q\) extensions of \(\Omega\) ramified at pairwise disjoint nonempty subsets \(g H_K \cdot \mathfrak{P}_0\) of \(\mathcal{S}_{p_0}(\Omega)\). In particular, no conjugate \(g(M \cdot \Omega)\) can lie in the compositum of the remaining conjugates (which is unramified at \(g H_K \cdot \mathfrak{P}_0\)), so these conjugates are linearly disjoint over \(\Omega\) and
\[V = \operatorname{Gal}(\mathcal{E}/\Omega) \;\xrightarrow{\;\sim\;}\; \prod_{g H_K \in G_\Omega/H_K} \operatorname{Gal}\big(g(M \cdot \Omega)/\Omega\big) \;\cong\; \mathbb{F}_q^{G_\Omega/H_K}.\]
For any \(g \in G_\Omega\), the inertia group \(I_{g(\mathfrak{P}_0)}(V) \subseteq V\) is the \(1\)-dimensional coordinate line \(\mathbb{F}_q \cdot e_{g H_K}\), so for all \(g_1, g_2 \in G_\Omega\),
\[I_{g_1(\mathfrak{P}_0)}(V) = I_{g_2(\mathfrak{P}_0)}(V) \;\Longleftrightarrow\; g_1^{-1} g_2 \in H_K. \tag{6.1}\]
Choosing \(\mathfrak{Q}_0 \in \mathcal{S}_{p_0}(\Omega)\) above \(\mathfrak{q}_0\) and the unique \(g_0 \in G_\Omega\) with \(\mathfrak{P}_0 = g_0(\mathfrak{Q}_0)\), the identical calculation for \(N/L\) gives
\[I_{g_1(\mathfrak{P}_0)}(V) = I_{g_2(\mathfrak{P}_0)}(V) \;\Longleftrightarrow\; (g_1 g_0) H_L = (g_2 g_0) H_L \;\Longleftrightarrow\; g_1^{-1} g_2 \in g_0 H_L g_0^{-1}. \tag{6.2}\]
Comparing (6.1) and (6.2) gives \(H_K = g_0 H_L g_0^{-1}\), whence \(K = \Omega^{H_K} = g_0(\Omega^{H_L}) = g_0(L) \cong L\).
\end{proof}

\begin{proof}[Proof of Corollary C]
Let \(\tau_3 : G_K^3 \xrightarrow{\sim} G_L^3\) be an isomorphism of profinite groups, inducing \(\tau_2 : G_K^2 \xrightarrow{\sim} G_L^2\) and \(\tau_1 : B_K \xrightarrow{\sim} B_L\). If \(r_2(K) \ge 1\), then Theorem B yields \(K \cong L\). Assume now that \(r_2(K) = 0\), so \(K\) is totally real; by Theorem A(1), \(L\) is also totally real with \(r_1(K) = r_1(L) = [K : \mathbb{Q}] = [L : \mathbb{Q}]\). Choose a quadratic character \(\chi \in V_2(K)\) with \(f_K(\chi) = r_1(K)\) (for instance, corresponding to \(M = K(\sqrt{-1})\)), and set \(U := \ker(\chi) \subset B_K\), \(M := K_1^U\), \(U' := \tau_1(U) \subset B_L\), and \(N := L_1^{U'}\). By Theorem A (eq. (2.4)), \(r_2(N) = r_2(M) = [K : \mathbb{Q}] \ge 1\), so \(r_1(N) = [N : \mathbb{Q}] - 2r_2(N) = 0\). Thus \(M\) and \(N\) are totally imaginary quadratic extensions of the totally real fields \(K\) and \(L\), respectively. In particular, \(K\) is the unique maximal totally real subfield of \(M\): if \(E_0 \subseteq M\) is any totally real subfield not contained in \(K\), then \(E_0 \cdot K = M\) (since \([M : K] = 2\)) would be generated by two subfields whose images under every complex embedding lie in \(\mathbb{R}\), contradicting \(r_1(M) = 0\). Symmetrically, \(L\) is the unique maximal totally real subfield of \(N\).

Let \(\widetilde{U}_3 \subset G_K^3\) and \(\widetilde{U}'_3 \subset G_L^3\) be the preimages of \(U\) and \(U'\) under \(G_K^3 \twoheadrightarrow B_K\) and \(G_L^3 \twoheadrightarrow B_L\). Because \(M \subseteq K_1\), we have \(G_K^{[1]} \subseteq G_M\), whence \(G_K^{[2]} \subseteq G_M^{[1]}\) and \(G_K^{[3]} \subseteq G_M^{[2]}\). Therefore
\[(\widetilde{U}_3)^2 = \widetilde{U}_3 / (\widetilde{U}_3)^{[2]} = (G_M / G_K^{[3]}) / (G_M^{[2]} / G_K^{[3]}) = G_M / G_M^{[2]} = G_M^2,\]
and identically \((\widetilde{U}'_3)^2 = G_N^2\). Thus \(\tau_3\) induces a profinite isomorphism \(G_M^2 \xrightarrow{\sim} G_N^2\). Since \(r_2(M) \ge 1\), Theorem B produces a field isomorphism \(\phi : M \xrightarrow{\sim} N\). Because \(\phi\) must map the unique maximal totally real subfield of \(M\) onto that of \(N\), we have \(\phi(K) = L\), and hence \(K \cong L\).
\end{proof}

\section{\texorpdfstring{Concluding Remarks}{Concluding Remarks}}

Theorem B draws a sharp structural boundary between \(2\)-step nilpotent quotients and \(2\)-step solvable (metabelian) quotients of absolute Galois groups of number fields: whereas Koymans and Pagano \cite{KP24} showed that maximal \(2\)-step nilpotent quotients fail to distinguish non-isomorphic imaginary quadratic fields, the maximal metabelian quotient \(G_K^2\) determines every non-totally-real number field up to isomorphism. By Theorem A, \(G_K^2\) also unconditionally distinguishes totally real fields from non-totally-real fields, and Theorem B covers every number field failing Leopoldt's conjecture at any odd prime \(\ell\). Together, Theorems A and B yield a direct CM-descent proof of the full \(3\)-step solvable Neukirch--Uchida theorem (Corollary C) that avoids the Dirichlet \(L\)-series characterization of \cite{CdSLMS19} (as does the alternative proof in \cite{ST22}). For totally real number fields satisfying Leopoldt's conjecture at all odd primes, \(\Gamma_\ell(K) \cong \mathbb{Z}_\ell\) has rank \(1\) for every odd \(\ell\), and Question 1 of \cite{ST22} remains open.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}